\documentclass[11pt, a4paper]{article}
\usepackage[a4paper, margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,enumitem,array,longtable}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{problem}{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\PS}{\mathsf{PSPACE}}
\newcommand{\Ptime}{\mathsf{P}}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\PP}{\mathsf{PP}}
\newcommand{\MA}{\mathsf{MA}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\CeqP}{\mathsf{C_{=}P}}
\newcommand{\GapP}{\mathsf{GapP}}
\newcommand{\sharpP}{\#\mathsf{P}}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\eqr}[1]{\mathrel{\sim_{#1}}}
\newcommand{\neqr}[1]{\mathrel{\not\sim_{#1}}}
\newcommand{\TV}{d_{\mathrm{TV}}}

\title{Causal distance: comparing randomized computations\\ that must be matched in time}
\author{Sebastian Ben Daniel\\ \small Ben-Gurion University of the Negev\\ \small\texttt{sebastia@post.bgu.ac.il}}
\date{1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Two programs that output a fair bit can differ in when they commit to it. We study programs on ordered fair coins under causal distance, the least probability of output disagreement when the next coin of one tape may be copied or flipped, with that choice determined before the current coin arrives. This is the classical dyadic filtration metric applied to succinctly represented Boolean programs.

A coupling can encode an online prover. A companion theorem transforms any fixed-schedule public-coin protocol with a polynomial-size verdict circuit and value $v$ into two balanced programs at distance $\frac14-bv$, for an absolute $b>0$. Read order then changes the complexity. For explicit ordered binary decision diagrams that read the coins chronologically, exact distance takes $O(NW_FW_G)$ arithmetic operations. Moving a common selector of $O(\log N)$ bits to the front already makes a fixed-gap decision problem for polynomial-width diagrams $\PS$-complete. The companion papers also fix the scale of hardness and the role of degree. For balanced circuits, distinguishing $d=0$ from $d\ge\frac12-\frac\lambda N$ is $\PS$-complete for every $\lambda>\frac12$, already in $\mathsf{AC}^0[2]$, is in $\BPP$ at $\lambda=\frac1{256}$, and needs $2^{\Omega(N/\log N)}$ randomized queries for $\lambda>\frac9{16}$. Over $\F_2$, quadratics have a polynomial-time zero test and a deterministic relative approximation scheme; for cubics the zero test and the gap $c\,2^{-\log^*N}$ are $\PS$-complete, while every fixed additive gap is in polynomial time by a causal junta theorem. With one cut, where the coupling may rearrange whole suffixes after a fixed time, equivalence lies in $\CeqP^{\CeqP}$ and has threshold degree $\tilde\Theta(2^{n/2})$ with $n$ bits on each side, so no relativizing argument places it in $\PP$.

Here we prove that deciding whether a coupling with a given circuit budget achieves a given upper bound on disagreement is $\MA$-complete at inverse-polynomial promise gaps and $\NP^{\PP}$-complete at polynomial-bit rational thresholds. We also determine the least prediction rank that identifies every Boolean tree type on $N$ coins. It is $\lfloor N/2\rfloor$, with a unique extremal pair at every positive even depth. A worked stochastic satisfiability example shows how to turn a choice made online into a distance calculation. A survey section collects applications from companion papers and manuscripts and gives the location of each proof. This version also records which open problems of the first version have since been answered, by the author and by others.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Two programs, one coin}

Let $X=(X_1,\dots,X_N)$ be independent fair bits that arrive one at a time. Consider the programs
\[
 F(X)=X_1,\qquad G(X)=X_N .
\]
with $N\ge2$. Both output a fair bit, so no test on output distributions distinguishes them. Yet they behave differently in time: $F$ knows its answer after the first step, $G$ only at the last. Suppose we run the two programs side by side and try to make them agree under one rule: before the next fair input bit arrives, the matching chooses whether the second tape copies it or flips it, and the choice may depend on everything both tapes have shown so far. Then the second program's answer is a fresh fair bit at time $N$, independent of everything before it, including $X_1$, and the two answers disagree with probability exactly $1/2$, which is what two independent runs give. The rule matters. Once the joint past is fixed, $Y_N$ must still be a fair bit. Setting $Y_N=X_1$ would make it deterministic. The legitimate recoding $Y_N=X_N\oplus e_N$ uses the same-time bit; the choice made in advance is whether to copy or flip it. This distinction recurs in every reduction below.

By contrast, $F'(X)=X_1\oplus X_2\oplus\dots\oplus X_N$ and $G(X)=X_N$ can be made to agree on every run: let the second tape copy the first except at time $N$, where it flips $X_N$ by the parity of $X_1,\dots,X_{N-1}$. This is legal because the flip uses only the past, and it maps the uniform distribution to itself.

These two examples are the subject of this paper. A \emph{causal coupling} builds a second tape $Y$ bit by bit,
\begin{equation}\label{eq:coupling}
 Y_i=X_i\oplus e_i(X_1,\dots,X_{i-1}),
\end{equation}
with arbitrary flip functions $e_i$. The \emph{causal distance} between programs $F$ and $G$ with outputs in a common finite set is
\[
 d(F,G)=\min_{e}\Pr\bigl[F(X)\ne G(Y)\bigr].
\]
The deterministic couplings \eqref{eq:coupling} are exactly the automorphisms of the complete rooted binary tree of depth $N$, so $d$ is Hamming distance between truth tables minimized over tree automorphisms. In the language of stochastic analysis it is the adapted, or bicausal, optimal transport cost between the two output processes on the dyadic filtration, with cost $\mathbf 1\{F(x)\ne G(y)\}$; its zero set is isomorphism of labelled complete binary trees. Section~\ref{sec:origins} gives its history. We study the distance for programs given by circuits, branching programs and polynomials: which programs are close, what it costs to compute the distance from a description of the programs, and what the distance says about interaction, memory and commitment.

\subsection{Where the distance comes from}\label{sec:origins}

Total variation $\TV$, the distance behind indistinguishability, zero knowledge, pseudorandomness and property testing, compares output laws, and the couplings behind it may look at the whole random tape. It does not separate a computation that commits to its answer on coin~$1$ from one that commits on coin~$N$, and it does not model a prover, an online simulator, a streaming algorithm, a game hop or a Markovian coupling, each of which acts on the past only.

Causal distance adds that one constraint to optimal transport over fair coin tapes. The metric itself has been studied in four other areas:

\paragraph{Ergodic theory.} Vershik's theory of decreasing sequences of $\sigma$-algebras classifies filtrations up to isomorphism and decides when a filtration is standard \cite{Vershik}. For a dyadic filtration the basic tool is an iterated metric: start with a metric on the values at the last level, lift it one level up by optimal transport between the two children of a node, each of mass $\frac12$, and repeat up to the root. With the discrete metric on $\{0,1\}$ labels, one lifting step is exactly the recursion of Lemma~\ref{lem:basic}(c) normalized by the number of leaves, so the iterated metric between two labelled trees of depth $N$ is $d$. Heicklen and Hoffman used the finite metrics, in the form of Hamming distance minimized over automorphisms of the tree, to show that the $T,T^{-1}$ transformation is not standard \cite{HH}. Vershik and Zatitskiy study the graph of ordered pairs, whose level $n$ consists of the $0/1$ words of length $2^n$, each a pair of words of the previous level; it carries the dyadic tail filtration on which iterated metrics and scaled entropy are defined \cite{VZ17}, and they give combinatorial invariants of metric filtrations \cite{VZ}.

\paragraph{Stochastic analysis and finance.} Pflug and Pichler's nested distance compares scenario trees in multistage stochastic optimization \cite{Pflug,PP}; Lassalle's causal transport plans \cite{Lassalle} and the bicausal, or adapted, Wasserstein distance of Backhoff, Bartl, Beiglb\"ock and coauthors \cite{BBLZ,BBBE,BBP} require the coupling to respect the time order of both processes. These distances metrize the topologies in which optimal stopping and hedging are continuous \cite{BBBE,BBBE2}. Our $d$ is the case of the dyadic filtration with a $0/1$ terminal cost, and the one-sided distance $d_\to$ of Section~\ref{sec:survey} is the dyadic case of Lassalle's causal (not bicausal) transport. The prediction-process ranks we use are Hoover and Keisler's \cite{HK}, in the form of Bartl, Beiglb\"ock and Pammer \cite{BBP}.

\paragraph{Probability.} Co-adapted, or Markovian, couplings of Markov chains keep each chain Markov with respect to the joint past \cite{BK}; Kendall calls the general notion an immersion \cite{Kendall}. Path coupling and most coupling proofs of rapid mixing are of this kind. A causal coupling of the coin tapes that drive two copies of a chain is a Markovian coupling of the two copies, so the hardness results for $d$ transfer to Markovian couplings \cite{MC}.

\paragraph{Trees.} Distance zero is isomorphism of labelled complete binary trees, decided for explicit trees by the Aho--Hopcroft--Ullman encoding \cite{AHU} and for trees given by dags and linear tree grammars by Lohrey, Maneth and Peternek \cite{LMP}; the sizes of ordered and unordered dags are compared in \cite{LMR}.

\paragraph{A note on terminology.} ``Causal Wasserstein distance'' is also used for optimal transport constrained by the graph of a structural causal model \cite{CE}. That notion constrains the coupling by a causal graph between variables, not by time, and is different from ours.

\paragraph{Programs instead of explicit trees.} In these areas the processes are mostly given explicitly. On the tree side there is work on succinct inputs: isomorphism of unordered trees given by dags or linear tree grammars is decidable in polynomial time, and it is $\PS$-hard for nonlinear grammars~\cite{LMP}. What we add is a quantitative classification for succinctly represented Boolean computations, with a specified order of the randomness, a representation and a promise gap. With a program as input, a coupling is an online strategy, and restrictions of the distance correspond to known classes: with no cuts it is statistical difference, which is $\mathsf{SZK}$-complete; with one cut it lies in the counting hierarchy; bounding the size of the coupling gives $\MA$ and $\NP^{\PP}$; bounding the state it carries across a cut gives one-way communication complexity; with all cuts it is $\PS$-complete; and splitting the tape between two parties that cannot communicate gives nonlocal games. Section~\ref{sec:highlights} lists the results and Section~\ref{sec:tools} the tools behind them.

\subsection{Why the time order matters}\label{sec:why}

Comparisons of randomized programs usually look at their output distributions. Total variation answers the question whether some joint run of the two programs agrees with high probability, when the joint run may look at the whole random input before deciding anything. Many settings do not allow that.

\paragraph{Randomness that is consumed online.} A program that reads a random stream (a hardware source, a public beacon, the coins of a simulation that is replayed later) cannot wait for the end of the stream before it acts. Two implementations of the same randomized procedure are interchangeable in such a system when there is a translation of the stream, computed online, under which they agree run by run. Distance zero is exactly this: an online recoding of the randomness that preserves its law and makes the outputs equal on every run. A small distance says that such a recoding exists up to a small probability of disagreement. The first example shows that equal output distributions are far from sufficient, and the second that very different programs can be equivalent.

\paragraph{Interaction is transport that respects time.} In a public-coin interactive proof the prover answers each challenge knowing only the past. In a causal coupling the flip $e_i$ is chosen knowing only the past. Section~\ref{sec:interaction} makes the correspondence exact: there are explicit programs whose distance is an affine function of the value of a given protocol (Theorem~\ref{thm:vc}, which is \cite[Thm.~8.1]{CORE}), so the soundness of the protocol becomes the statement that no time-respecting matching can close a gap. This gives a supply of hard instances and, conversely, a way to read couplings as strategies.

\paragraph{A worked example.} Take the two clauses $u\lor r$ and $\neg u\lor\neg r$, where Nature chooses the fair bit $r$ and the score is the fraction of the two clauses satisfied. If the prover must choose $u$ before seeing $r$, either choice satisfies both clauses half the time and one clause the rest of the time, so the value is $v=\frac34$. If $r$ is revealed first, $u=1-r$ satisfies both clauses and $v=1$. The stochastic-CNF identity $d=\frac12-\frac v4$ of Proposition~\ref{prop:ssat} turns these values into distances $\frac5{16}$ and $\frac14$. All four programs are balanced, so their output laws are identical; the distance detects only when $r$ becomes available to the prover. This identity has different constants from the general compiler of Theorem~\ref{thm:vc}.

\paragraph{Memory after recoding.} How many bits of memory does a streaming computation need if we may first recode its random input in any way that respects time? At a fixed time the answer is the number of distinct residual types (Section~\ref{sec:memory}), and for random access the constants can be computed exactly. A simple case already shows the effect: testing whether two consecutive $m$-bit words are equal needs $2^m$ states at the midpoint, but after the recoding $(x,y)\mapsto(x,y\oplus x)$ the task is to test whether the second word is zero, which needs one state at the midpoint and two afterwards.

\paragraph{When a computation reveals its output.} The distance between two balanced programs is controlled by how the conditional means of their outputs move over time (Section~\ref{sec:energy}). In particular a program can be far from its own complement only if no single time step reveals much of its output; the converse fails. The movement of the conditional mean is also the quantity that coin-flipping attacks exploit.

\paragraph{Computing adapted transport.} Adapted Wasserstein distances are used in mathematical finance and multistage stochastic optimization to compare scenario trees, and they are computed by backward dynamic programming. On the dyadic filtration the dynamic program runs over pairs of states, so it is efficient when the processes have few states in time order (Theorem~\ref{thm:obdd}). The complexity results below say what happens otherwise: for processes given by small circuits, or by small programs that read their randomness out of order, the exact problem and several approximate versions are $\PS$-complete.

\subsection{Results}\label{sec:highlights}

\paragraph{Proved here.} The following are proved in full in this paper, at the locations given.
\begin{itemize}[leftmargin=1.2em,nosep]
\item The least prediction rank that identifies every type is $\lfloor N/2\rfloor$, and at every positive even depth $2r$ exactly one unordered pair of distinct types survives rank $r-1$, at distance $2^{-r}$ (Theorem~\ref{thm:K}, proof in Section~\ref{sec:structure}). For general processes the sharp bound is $N-1$ \cite[Thms.~4.11 and~7.1]{BBP}; the exact Boolean dyadic threshold and its uniqueness are new.
\item Couplings computed by circuits of a given size: deciding whether one achieves a given disagreement is $\MA$-complete at inverse-polynomial gaps and $\NP^{\PP}$-complete with polynomial-bit rational thresholds (Theorem~\ref{thm:sizecoupling}, proof following the statement). Estimating the disagreement of a given coupling circuit is ordinary sampling; the existential quantifier over circuits is what the theorem classifies.
\item Exact distance with $O(NW_FW_G)$ arithmetic operations for OBDDs that read in time order, and parts (a) and (b) of the read-order theorem (Theorems~\ref{thm:obdd} and~\ref{thm:order}(a,b), proofs in Appendix~\ref{app:proofs}).
\item The basic properties, the address lemma, the one-step coupling bound and its consequence for the distance to the complement (Proposition~\ref{prop:onestep} and Corollary~\ref{prop:complement}), lifting, and the counting-hierarchy bounds for ranks and cuts (Propositions~\ref{prop:rankCH} and~\ref{prop:kcut-Ek}).
\end{itemize}

\paragraph{Taken from the public companion papers.} The value compiler (Theorem~\ref{thm:vc}) is \cite[Thm.~8.1]{CORE}, and the stochastic-CNF identity (Proposition~\ref{prop:ssat}) is \cite[Thm.~13.1]{CORE}. In the read-order theorem, part (c) is \cite[Cor.~11.1]{CORE}, the fixed-gap result with an $O(\log N)$-bit selector read first, part (d), is \cite[Cor.~11.2]{CORE}, and part (e) is \cite[Thm.~11.4, Prop.~11.5]{CORE}; the hardness theorem (Theorem~\ref{thm:hard}) is \cite[Thm.~3.1]{CORE}. The results named in the abstract are located as follows: the gap $\frac12-\frac\lambda N$ for circuits is \cite[Thm.~14.2]{CORE} (Proposition~\ref{prop:D}), the $\BPP$ test at $\lambda=\frac1{256}$ follows from \cite[Thm.~4.1]{QUAD} (Theorem~\ref{thm:energy}), and the query bound is \cite[Thm.~7.8]{RANK} (Theorem~\ref{thm:query-linear}); quadratics are \cite[Thm.~2.1]{QUAD}, cubics are Theorem~\ref{thm:cubic} from~\cite{CUB}, and one cut is Theorem~\ref{thm:onecut} from~\cite[Thms.~6.2, 6.4, Cor.~6.5, Sec.~6.2]{RANK}. The rest of the complexity map of Section~\ref{sec:map}, summarized in Table~\ref{tab:map}, is proved in~\cite{QUAD,CUB,RANK,MEM}, with theorem numbers given where each result is stated. A later manuscript~\cite{TOS} lowers the constant $\frac9{16}$ of the query bound to every $\lambda>\frac12$ and shows that $\frac12$ is the exact threshold for a class of references (Section~\ref{sec:map}).

\paragraph{Applications.} Section~\ref{sec:survey} describes results of further companion papers and manuscripts~\cite{MC,EX,CC,KCUT,PRIV,QBF,CIRC,OBA,OFL,AMP,META,STREAM,CPT,TOS,TOT,PAS,CRYPTO,QCD,PRHL,STAGED} in statistical zero knowledge, verification of differential privacy, circuit classes, Boolean function analysis, hardness amplification, meta-complexity, streaming, property testing, coin flipping, cryptographic game hopping, entangled games, program logics, Markov chain couplings, option pricing and constraint satisfaction with staged revelation. Their proofs are in those papers. Four of them are public~\cite{MC,EX,CC,KCUT}; the others are not yet, and we do not state any of them here as results of this paper.

\paragraph{Limits.} The framework gives no lower bounds for explicit circuits. Its hardness results concern succinct inputs, mostly promise problems, and several gaps are open (Section~\ref{sec:open}). The undecidability of the entangled distance rests on $\mathsf{MIP}^*=\mathsf{RE}$ and reductions we cite without rederiving them~\cite{QCD}. None of the results stated as theorems depends on a conjecture.

\paragraph{Publication status.}
The first version of this overview and~\cite{CORE} are posted on arXiv; \cite{QUAD,CUB,RANK,MEM,MC,EX,CC} are posted on Preprints.org; \cite{KCUT} is posted on the Hexagon preprint server; and \cite{PRIV,QBF,CIRC,OBA,OFL,AMP,META,STREAM,CPT,TOS,TOT,PAS,CRYPTO,QCD,PRHL,STAGED} are manuscripts not yet posted. All results cited from companion papers carry theorem numbers of the current versions.

\paragraph{This version.}
This version supersedes the first one, arXiv:2612.12703v1. Sections and theorems are numbered differently there; for example, the conjecture on cuts is Conjecture~7.1 in that version, where it is stated one level lower, and Conjecture~\ref{conj:cuts} here (see the remark after it). Problems~\ref{pr:mse} and~\ref{pr:levels} to~\ref{pr:coalition} keep their numbers. The statements quoted from~\cite{KCUT} follow its posted version. Three groups of results are later than the first version: the answers to Problem~\ref{pr:coalition} in~\cite{CC} and to the query part of Problem~\ref{pr:window} in~\cite{TOS}; the results announced by Kuosa~\cite{Kuosa} on Problems~\ref{pr:mse}, \ref{pr:levels}, \ref{pr:odd} and~\ref{pr:rankgap} and on Conjecture~\ref{conj:cuts}; and the results of~\cite{TOT,PAS,STAGED} described in Section~\ref{sec:survey}. We have not verified the proofs of~\cite{Kuosa}, and we quote its results as announced.

\paragraph{Organization.} Section~\ref{sec:defs} gives definitions and basic facts. Section~\ref{sec:structure} treats invariants and proves Theorem~\ref{thm:K}. Section~\ref{sec:uses} develops the four uses sketched above, including Theorem~\ref{thm:sizecoupling}. Section~\ref{sec:map} is the complexity map. Section~\ref{sec:survey} surveys the framework across complexity theory and Section~\ref{sec:tools} describes the common tools. Section~\ref{sec:related} discusses further related work and Section~\ref{sec:open} open problems. Appendix~\ref{app:proofs} contains proofs of map results not written up elsewhere.

\section{Definitions and first properties}\label{sec:defs}

\subsection{Tapes, couplings and the distance}

A \emph{tape} is a string $X=(X_1,\dots,X_N)$ of independent fair bits; bit $X_i$ arrives at time $i$. A \emph{program} is a function $F:\{0,1\}^N\to\Sigma$ into a finite set; it may be given by a circuit, a decision tree, a branching program or a polynomial over $\F_2$, and it may read its input in any order. The time order of the tape is fixed and is the only order the couplings must respect. $F$ is \emph{balanced} if $\Sigma=\{0,1\}$ and $\Pr[F(X)=1]=1/2$.

A \emph{causal coupling} is given by flip functions $e_i:\{0,1\}^{i-1}\to\{0,1\}$ as in \eqref{eq:coupling}. Since $Y_{<i}$ is a function of $X_{<i}$, letting $e_i$ read $Y_{<i}$ as well changes nothing. A \emph{randomized} causal coupling lets $e_i$ also read private random bits.

\begin{lemma}\label{lem:basic}
\begin{enumerate}[label=(\alph*),nosep]
\item The maps $X\mapsto Y$ of \eqref{eq:coupling} are exactly the automorphisms of the complete rooted binary tree of depth $N$, acting on its leaves. Each preserves the uniform distribution.
\item A randomized causal coupling is a mixture of deterministic ones, so it achieves no smaller disagreement.
\item For prefixes $u,u'$ of length $i$ let $c(u,u')$ be the least number of disagreeing leaf pairs over automorphisms between the subtrees below $u$ and below $u'$. Then $c(u,u')=\mathbf 1\{F(u)\ne G(u')\}$ for $i=N$, and for $i<N$
\[
 c(u,u')=\min\bigl\{c(u0,u'0)+c(u1,u'1),\ c(u0,u'1)+c(u1,u'0)\bigr\}.
\]
Moreover $d(F,G)=2^{-N}c(\varnothing,\varnothing)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choosing $e_i(u)$ for each prefix $u$ is choosing, at the node $u$, whether to exchange its two children; every automorphism of the rooted tree is such a choice. (b) Fix the private bits; what remains is a deterministic coupling, and an average is at least the minimum. (c) An automorphism that maps $u$ to $u'$ either keeps or exchanges the children, then acts independently below the two pairs. Each leaf has probability $2^{-N}$.
\end{proof}

Evaluated depth first, the recursion in (c) uses $N$ levels and counts of $O(N)$ bits, so $d(F,G)$ can be computed in polynomial space whenever $F$ and $G$ can be evaluated in polynomial space.

\begin{proposition}\label{prop:metric}
Let $F,G,H$ have outputs in a common set $\Sigma$.
\begin{enumerate}[label=(\alph*),nosep]
\item $d$ is a pseudometric: $d(F,G)=d(G,F)$ and $d(F,H)\le d(F,G)+d(G,H)$. It is invariant under causal recoding: $d(F\circ\pi,G\circ\pi')=d(F,G)$ for tree automorphisms $\pi,\pi'$.
\item $d(F,G)=0$ if and only if the trees labelled by $F$ and $G$ are isomorphic as rooted binary trees.
\item $\TV(F(X),G(X))\le d(F,G)$.
\item If $F$ and $G$ are balanced then $d(F,G)\le 1/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The automorphisms form a group: inverses give symmetry and composition gives the triangle inequality. (b) The minimum is over a finite set, so $d=0$ is attained by an automorphism. (c) Under any coupling $Y$ is uniform, and the probability that two random variables differ is at least the total variation between their laws. (d) Let every $e_i$ be a fresh private fair bit. Then $Y$ is uniform and independent of $X$, the disagreement is $1/2$, and (b) of Lemma~\ref{lem:basic} gives $d\le1/2$.
\end{proof}

We call the orbit of $F$ under tree automorphisms its \emph{type}. The type is represented by a canonical form that sorts the two children of every node recursively, as in the Aho--Hopcroft--Ullman encoding of unordered trees \cite{AHU}. Counting the types shows how much the time structure refines the output distribution. Write $a(N)$ for the number of types of Boolean functions on $N$ bits. A type of height $N+1$ is an unordered pair of types of height $N$, so
\[
 a(0)=2,\qquad a(N+1)=\frac{a(N)\bigl(a(N)+1\bigr)}2 ,
\]
giving $2,3,6,21,231,26796,\dots$, a doubly exponential sequence (OEIS A007501), while the output distribution takes only $2^N+1$ values.

\subsection{Three examples and the address lemma}

\begin{example}[Dictators]\label{ex:dict}
For $i<j$, $d(X_i,X_j)=1/2$. Under any coupling, $Y_j=X_j\oplus e_j(X_{<j})$ and $X_j$ is independent of $X_{<j}$, which determines $X_i$; so $\Pr[X_i=Y_j\mid X_{<j}]=1/2$.
\end{example}

\begin{example}[Parity]\label{ex:parity}
$d(X_1\oplus\dots\oplus X_N,\ X_N)=0$, by $e_N=X_1\oplus\dots\oplus X_{N-1}$ and $e_i=0$ for $i<N$. More generally, $d(F,G)=0$ whenever $G(x)=F(x_1,\dots,x_{i-1},x_i\oplus h(x_{<i}),x_{i+1},\dots,x_N)$.
\end{example}

\begin{example}[Equality]\label{ex:eq}
Let $x,y$ be consecutive $m$-bit words, $F=\mathbf 1\{x=y\}$ and $G=\mathbf 1\{y=0\}$. The recoding $y\mapsto y\oplus x$ is causal, so $d(F,G)=0$. A one-pass program for $F$ needs $2^m$ states after reading $x$; one for $G$ needs one state there and two afterwards.
\end{example}

The next lemma is the workhorse of the hardness results. It turns the question whether two coloured prefixes can be matched into Boolean distance at an exact rate.

\begin{lemma}[Address lemma]\label{lem:address}
Let $n<N$, $K=N-n$, and let $a,b:\{0,1\}^n\to[K]$ be any functions. Put
\[
 F(x)=x_{n+a(x_{\le n})},\qquad G(y)=y_{n+b(y_{\le n})}.
\]
Then $F$ and $G$ are balanced and
\[
 d(F,G)=\tfrac12\bigl(1-p^*\bigr),\qquad p^*=\max_e\Pr\bigl[a(X_{\le n})=b(Y_{\le n})\bigr],
\]
the maximum over causal couplings of the first $n$ bits.
\end{lemma}

\begin{proof}
Balance holds because the output is a suffix bit at an address fixed before the suffix begins. Fix a coupling and condition on the first $n$ bits of both tapes, which fixes the addresses $\alpha=n+a(X_{\le n})$ and $\beta=n+b(Y_{\le n})$. If $\alpha<\beta$ then $X_\beta$ is independent of $X_{<\beta}$, which determines both $X_\alpha$ and $e_\beta$, so $\Pr[X_\alpha=Y_\beta\mid X_{<\beta}]=1/2$. The case $\alpha>\beta$ is symmetric. So the conditional disagreement is exactly $1/2$ on unequal addresses and at least $0$ on equal ones, and $d\ge\frac12(1-p^*)$. Conversely, run an optimal coupling on the first $n$ bits and the identity on the suffix.
\end{proof}

\subsection{Invariants}\label{sec:invariants}

Fixing a prefix $u$ of length $i$ leaves the \emph{residual} $F_u$ on the remaining bits. The following invariants of the type of $F$ are used throughout.

\paragraph{Energy profile.} For Boolean $F$ write $m_F(u)$ for the conditional mean of the sign $(-1)^{F}$ after prefix $u$, and for $|u|=i-1$ put
\[
 a_i(u)=\tfrac12\bigl(m_F(u1)-m_F(u0)\bigr),\qquad v_i(F)=\E_u\,a_i(u)^2 ,
\]
with $u$ uniform. The increments of the martingale $m_F$ have squares $a_i^2$, so $\sum_iv_i(F)=1-m_F(\varnothing)^2=4p(1-p)$ with $p=\Pr[F=1]$; for balanced $F$ the sum is $1$. The profile $(v_1,\dots,v_N)$ records when, on average, the computation reveals its output.

\paragraph{Ranks.} Rank $0$ of a node is its height and its conditional mean. Rank $k+1$ of a node is the law of the sequence of rank-$k$ values seen along the path from that node to a uniformly random leaf below it. This is the prediction-process hierarchy of Hoover and Keisler \cite{HK}, specialized to the dyadic filtration and a single terminal bit; rank $1$ corresponds to Aldous's prediction process, and the energy profile is a function of rank $1$ at the root. Write $R_k(F)$ for rank $k$ at the root and $\kappa(N)$ for the least $k$ such that $R_k(F)=R_k(G)$ implies $d(F,G)=0$ for all $F,G$ on $N$ bits.

\paragraph{Cut distances.} For a set $C$ of cut times, cut the tape into blocks at the times in $C$. A $C$-coupling may apply to each block any permutation of its values, chosen as a function of the earlier blocks of both tapes; $d_C$ is the least disagreement over $C$-couplings. With no cuts, $d_\varnothing$ is the total variation between the output laws; with all $N-1$ cuts, $d_C=d$; and $d_C$ increases with $C$. So the cut distances interpolate between comparing output distributions and comparing computations.

\paragraph{Representations.} We consider truth tables, decision trees, ordered binary decision diagrams (OBDDs, one pass or several, in time order or another order), polynomials over $\F_2$ of bounded degree, and circuits. Hardness and algorithms depend strongly on the representation, because the explicit problem on truth tables is easy: $d=0$ is isomorphism of explicit trees, and Lemma~\ref{lem:basic}(c) computes $d$ in time polynomial in $2^N$.

\section{Structure: ranks, cuts and types}\label{sec:structure}

\subsection{The rank hierarchy has exactly half the depth}

By Theorem~4.11 of Bartl, Beiglb\"ock and Pammer \cite{BBP}, for processes with $N$ time steps equality of rank $N-1$ is equality of all ranks and is the same as adapted Wasserstein distance zero, and their Theorem~7.1 shows that $N-1$ cannot be lowered in general. On the dyadic Boolean class half the depth suffices, and the extremal pair is unique when $N$ is even.

Identify a type of height $h$ with an isomorphism class of complete binary trees of height $h$ with leaves labelled $0,1$, and write $T=\{A,B\}$ for the type with children $A,B$. For a uniformly random root-to-leaf path $T=T_0,T_1,\dots,T_h$ let $R_0(T)$ be the height and the fraction of $1$-leaves (an affine function, $(1-m)/2$, of the conditional mean $m\in[-1,1]$ of $(-1)^F$ used in Section~\ref{sec:invariants}), and for $k\ge1$ let $R_k(T)=\mu^k_T$ be the law of $(R_{k-1}(T_0),\dots,R_{k-1}(T_h))$. Write $T\eqr kT'$ if $R_k(T)=R_k(T')$. Prepending a value $\rho$ to every path is written $\delta_\rho\otimes\cdot$, so for $T=\{A,B\}$
\begin{equation}\label{eq:rankrec}
 \mu^k_T=\delta_{R_{k-1}(T)}\otimes\tfrac12\bigl(\mu^k_A+\mu^k_B\bigr).
\end{equation}
Every path in the support of $\mu^k_T$ starts with $R_{k-1}(T)$, so $\eqr k$ refines $\eqr{k-1}$. Define the \emph{selector pairs}
\begin{gather*}
 F_1=\{\{0,0\},\{1,1\}\},\qquad G_1=\{\{0,1\},\{0,1\}\},\\
 F_{r+1}=\{\{F_r,F_r\},\{G_r,G_r\}\},\qquad G_{r+1}=\{\{F_r,G_r\},\{F_r,G_r\}\}.
\end{gather*}
So $F_1=x_1$ and $G_1=x_2$; $F_{r+1}$ uses its first bit to choose between $F_r$ and $G_r$, and $G_{r+1}$ uses its second bit. These are the dyadic form of the construction of \cite{BBP}, in which a fair coin is learnt by one process one step before the other.

\begin{theorem}\label{thm:K}
$\kappa(h)=\lfloor h/2\rfloor$ for all $h\ge0$. Moreover, for every $r\ge1$ the only two distinct types of height $2r$ that agree on ranks $0,\dots,r-1$ are $F_r$ and $G_r$, and $d(F_r,G_r)=2^{-r}$.
\end{theorem}

The proof uses three facts.

\begin{lemma}[Decomposition]\label{lem:dec}
Let $k\ge1$ and let $T=\{A,B\}$, $T'=\{C,D\}$ have the same height. Then $T\eqr kT'$ if and only if $\mu^k_A+\mu^k_B=\mu^k_C+\mu^k_D$. Moreover:
\begin{enumerate}[label=(\alph*),nosep]
\item if $A\neqr{k-1}B$ (a \emph{split} node), the sum determines the multiset $\{\mu^k_A,\mu^k_B\}$;
\item a split node and an \emph{unsplit} node ($A\eqr{k-1}B$) are never $\eqr k$-equivalent.
\end{enumerate}
\end{lemma}

\begin{proof}
First, $R_j(T)$ is a function of the multiset $\{R_j(A),R_j(B)\}$ for every $j\ge0$: for $j=0$ the mean of $T$ is the average of the means, and for $j\ge1$ use \eqref{eq:rankrec}, noting that $R_{j-1}(T)$ is by induction a function of $\{R_{j-1}(A),R_{j-1}(B)\}$ and that $R_{j-1}(A)$ is the first coordinate of every path in the support of $\mu^j_A$. Now the first coordinates of the support of $\mu^k_A+\mu^k_B$, with their masses, give the multiset $\{R_{k-1}(A),R_{k-1}(B)\}$, hence $R_{k-1}(T)$, hence $\mu^k_T$ by \eqref{eq:rankrec}. Conversely $\mu^k_T$ gives $\frac12(\mu^k_A+\mu^k_B)$ by deleting the first coordinate. For (a), split the sum according to the first coordinate. For (b), the sum has two distinct first coordinates in the split case and one in the unsplit case.
\end{proof}

\begin{lemma}[Propagation]\label{lem:prop}
If $\eqr{k-1}$ is equality of types at height $h$, then $\eqr k$ is equality of types at height $h+1$.
\end{lemma}

\begin{proof}
Let $\{A,B\}\eqr k\{C,D\}$. In the split case, $\{[A]_k,[B]_k\}=\{[C]_k,[D]_k\}$ by Lemma~\ref{lem:dec}(a), and $\eqr k$ refines $\eqr{k-1}$, which is equality at height $h$. In the unsplit case $A=B$ and $C=D$, so $2\mu^k_A=2\mu^k_C$, hence $A\eqr kC$ and $A=C$.
\end{proof}

\begin{lemma}[Selector pairs]\label{lem:sel}
For $r\ge1$, $F_r\eqr{r-1}G_r$ and $F_r\neqr rG_r$.
\end{lemma}

\begin{proof}
For $r=1$ both have mean $1/2$, the children of $F_1$ have means $0$ and $1$ (split at rank $1$) and those of $G_1$ are equal (unsplit), so Lemma~\ref{lem:dec}(b) separates them. Assume the claim for $r$ and write $X=F_r$, $Y=G_r$. Since $X\eqr{r-1}Y$, the nodes $\{X,X\}$, $\{Y,Y\}$, $\{X,Y\}$ have the same rank $r-1$, say $\rho$ (by Lemma~\ref{lem:dec}, or by comparing means if $r=1$). By \eqref{eq:rankrec},
\[
 \mu^r_{\{X,X\}}+\mu^r_{\{Y,Y\}}=\delta_\rho\otimes\bigl(\mu^r_X+\mu^r_Y\bigr)=2\mu^r_{\{X,Y\}},
\]
so $F_{r+1}\eqr rG_{r+1}$. On the other hand $\mu^r_{\{X,X\}}=\delta_\rho\otimes\mu^r_X\ne\delta_\rho\otimes\mu^r_Y=\mu^r_{\{Y,Y\}}$ because $X\neqr rY$. So the root of $F_{r+1}$ is split at rank $r+1$ while the root of $G_{r+1}$ is not, and Lemma~\ref{lem:dec}(b) gives $F_{r+1}\neqr{r+1}G_{r+1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:K}]
Heights $0$ and $1$ are separated by the mean. For $r\ge1$ let $H(r)$ be the statement: at height $2r$, (a) $\eqr r$ is equality of types, and (b) the only nontrivial class of $\eqr{r-1}$ is $\{F_r,G_r\}$.

\emph{Base.} The six types of height $2$ have means $0,\frac14,\frac12,\frac12,\frac34,1$; the two of mean $\frac12$ are $F_1$ and $G_1$, which Lemma~\ref{lem:sel} separates at rank $1$.

\emph{Step 1: $\eqr r$ is equality at height $2r+1$.} Let $\{A,B\}\eqr r\{C,D\}$ at height $2r+1$. If the nodes are split, use Lemma~\ref{lem:dec}(a) and $H(r)$(a). If they are unsplit, $A\eqr{r-1}B$ and $C\eqr{r-1}D$, and all four share one value of rank $r-1$. By $H(r)$(b) each pair is $\{Z,Z\}$ or a pair from $\{F_r,G_r\}$, so the sums $\mu^r_A+\mu^r_B$ are among $2\mu^r_Z$, $\mu^r_{F_r}+\mu^r_{G_r}$, $2\mu^r_{F_r}$, $2\mu^r_{G_r}$. Two sums $2\mu^r_Z=2\mu^r_{Z'}$ give $Z=Z'$ by $H(r)$(a). A singleton class $\{Z\}$ does not share its rank-$(r-1)$ value with $F_r$, so $2\mu^r_Z$ is never compared with the last three. Among the last three, equality of two sums forces $\mu^r_{F_r}=\mu^r_{G_r}$, contrary to Lemma~\ref{lem:sel}. So $\{A,B\}=\{C,D\}$.

\emph{Step 2: $\eqr{r+1}$ is equality at height $2r+2$.} Lemma~\ref{lem:prop} and Step 1.

\emph{Step 3: the classes of $\eqr r$ at height $2r+2$.} Let $T=\{A,B\}\eqr rT'=\{C,D\}$ with $T\ne T'$. Split nodes are handled by Step 1, so $T$ and $T'$ are unsplit and $A,B,C,D$ share one value $\rho$ of rank $r-1$. Write $A=\{a_1,a_2\}$ and so on, with grandchildren of height $2r$. By \eqref{eq:rankrec} and cancellation of $\delta_\rho\otimes$,
\begin{equation}\label{eq:grand}
 \mu^r_{a_1}+\mu^r_{a_2}+\mu^r_{b_1}+\mu^r_{b_2}=\mu^r_{c_1}+\mu^r_{c_2}+\mu^r_{d_1}+\mu^r_{d_2}.
\end{equation}
Restrict \eqref{eq:grand} to paths whose first coordinate is the rank-$(r-1)$ value of a given class of $\eqr{r-1}$ at height $2r$. For a singleton class $\{Z\}$ the restriction reads $m\mu^r_Z=m'\mu^r_Z$, so the multiplicities agree. For the class $\{F_r,G_r\}$ it reads $m_F\mu^r_{F_r}+m_G\mu^r_{G_r}=m'_F\mu^r_{F_r}+m'_G\mu^r_{G_r}$ with $m_F+m_G=m'_F+m'_G$, so $(m_F-m'_F)(\mu^r_{F_r}-\mu^r_{G_r})=0$ and $m_F=m'_F$. Hence $T$ and $T'$ are two different pairings of one multiset $\{w,x,y,z\}$ of grandchildren; label them $T=\{\{w,x\},\{y,z\}\}$ and $T'=\{\{w,y\},\{x,z\}\}$.

The four nodes $\{w,x\}$, $\{y,z\}$, $\{w,y\}$, $\{x,z\}$ all have rank-$(r-1)$ value $\rho$. By Lemma~\ref{lem:dec} at rank $r-1$ (or by means if $r=1$), $\{w,x\}\eqr{r-1}\{w,y\}$ gives $x\eqr{r-1}y$, and $\{w,x\}\eqr{r-1}\{x,z\}$ gives $w\eqr{r-1}z$. If $x=y$ or $w=z$ the two pairings coincide. Otherwise $H(r)$(b) gives $\{x,y\}=\{w,z\}=\{F_r,G_r\}$, and the two pairings are $\{\{F_r,F_r\},\{G_r,G_r\}\}=F_{r+1}$ and $\{\{F_r,G_r\},\{F_r,G_r\}\}=G_{r+1}$. With Lemma~\ref{lem:sel} this is $H(r+1)$(b), and Step 2 is $H(r+1)$(a).

\emph{Values of $\kappa$.} $H(r)$ and Lemma~\ref{lem:sel} give $\kappa(2r)=r$. Step 1 gives $\kappa(2r+1)\le r$, and the types $\{F_r,F_r\}\ne\{F_r,G_r\}$ agree up to rank $r-1$ by Lemma~\ref{lem:dec}, so $\kappa(2r+1)=r$.

\emph{Distance.} By Lemma~\ref{lem:basic}(c), for types $\{A,B\}$ and $\{C,D\}$ of equal height, $d(\{A,B\},\{C,D\})=\frac12\min\{d(A,C)+d(B,D),\,d(A,D)+d(B,C)\}$. Both children of $G_{r+1}$ equal $\{F_r,G_r\}$, so with $\delta=d(F_r,G_r)$,
\[
 d(F_{r+1},G_{r+1})=\tfrac12\bigl(d(\{F_r,F_r\},\{F_r,G_r\})+d(\{G_r,G_r\},\{F_r,G_r\})\bigr)=\tfrac12\bigl(\tfrac\delta2+\tfrac\delta2\bigr)=\tfrac\delta2 .
\]
Since $d(F_1,G_1)=d(x_1,x_2)=1/2$ by Example~\ref{ex:dict}, $d(F_r,G_r)=2^{-r}$.
\end{proof}

Each rank resolves two levels of the tree, which is why the threshold is half the depth. At odd heights the threshold collisions are not unique: at height $5$ rank $1$ has $467$ classes of size at least two. The exhaustive counts of distinct invariants for small $N$ are below; the last column shows the single rank-$2$ collision at $N=6$, which is $(F_3,G_3)$.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$N$ & types & energy profile & rank $0$ & rank $1$ & rank $2$\\
\midrule
2 & 6 & 4 & 5 & 6 & 6\\
3 & 21 & 13 & 9 & 21 & 21\\
4 & 231 & 119 & 17 & 230 & 231\\
5 & 26\,796 & 6\,306 & 33 & 26\,289 & 26\,796\\
6 & 359\,026\,206 & -- & -- & -- & 359\,026\,205\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Lifting.} For $s$ on $N$ bits let $\mathrm{Lift}(s)$ on $N+2$ bits output $x_{N+1}$ if $s(x_{\le N})=0$ and $x_{N+2}$ otherwise. Then $\mathrm{Lift}(s)$ and $\mathrm{Lift}(s')$ have the same type exactly when $s$ and $s'$ do, $R_{k+1}(\mathrm{Lift}\,s)=R_{k+1}(\mathrm{Lift}\,s')$ exactly when $R_k(s)=R_k(s')$, and $d(\mathrm{Lift}\,s,\mathrm{Lift}\,s')=\frac12d(s,s')$ (Proposition~\ref{prop:lift}). Lifting is a polynomial-time reduction from rank-$k$ equality to rank-$(k+1)$ equality.

\subsection{Fixed ranks are blind near the maximum}

How far apart can two balanced functions be if they agree at rank $k$? Let $\delta_k(N)$ be the largest such distance on $N$ bits.

\begin{theorem}[{\cite[Thm.~4.2, Cor.~4.3]{RANK}; \cite[Prop.~3.1]{RANK}}]\label{thm:tower}
For $r,a\ge1$ and $K=2^a$ there are balanced \emph{tower pairs} on $2a+(r-1)Ka+K$ bits that agree on ranks $0,\dots,r$ and are at distance exactly $\frac12(1-\frac1K)^r$. Consequently, for $N\ge16$ and $1\le r\le N/(4\log_2N)$,
\[
 \tfrac12\exp\bigl(-8r^2\log_2N/N\bigr)\ \le\ \delta_r(N)\ \le\ \tfrac12-\tfrac1{128N}.
\]
For $r=1$ the lower bound improves to $\frac12-\frac1{2M}$ with $M$ the largest power of two such that $M+2\log_2M\le N$.
\end{theorem}

\begin{proof}[Idea]
The tape holds two addresses $\alpha,\beta\in[K]$, then $r-1$ blocks of $K$ symbols over $[K]$, then $K$ bits. $F$ follows a chain of pointers from $\alpha$ through the blocks to an output bit; $G$ does the same from $\beta$. Agreement lifts one rank per block, and by the address lemma two symbols at different positions agree with probability exactly $1/K$ under every coupling. For $r=1$ and the single block of signs, the conditional mean of either function stays at $1/2$ and then jumps once, at a uniformly random time, so the rank-$1$ invariants coincide. The upper bound is Theorem~\ref{thm:energy}, since equal rank $1$ gives equal energy profiles. For $K=2$ the tower pair is the selector pair $(F_{r+1},G_{r+1})$.
\end{proof}

So a test that reads any fixed rank cannot certify a distance below $\frac12-O(\log N/N)$, while the energy profile, a function of rank $1$, already certifies $\frac12-\frac1{128N}$. Fixed ranks gain at most a logarithmic factor over the energy profile in this range, and no rank below about $\sqrt{N/\log N}$ can certify any constant distance.

Kuosa~\cite[Thms.~8 and~15]{Kuosa} announces the exact first-order behaviour: $\delta_r(N)=\frac12-\frac{1+o(1)}{2N}$ if and only if $r=o(N/\log N)$, and $1-2\delta_1(N)=\frac1N+\frac{\log_2N}{N^2}+O(N^{-2})$. This would settle Problem~\ref{pr:rankgap}.

\subsection{Cuts against ranks}

For a cut set $C$, $d_C(F,G)=0$ exactly when the \emph{$C$-types} agree, where the $C$-type of a tree is its number of $1$-leaves if $C=\varnothing$ and otherwise the multiset of the types, for the remaining cuts, of the subtrees at the first cut. These are Pflug's nested distributions on the dyadic tree \cite{Pflug}.

\begin{theorem}[{\cite[Thms.~5.3--5.4, Cor.~5.5]{RANK}}]\label{thm:cuts}
\begin{enumerate}[label=(\alph*),nosep]
\item If $R_k(F)=R_k(G)$, then $d_C(F,G)=0$ for every set $C$ of at most $k$ cuts.
\item Let $\kappa_{\mathrm{cut}}(N)$ be the least $k$ such that $d_C(F,G)=0$ for all $|C|\le k$ forces $d(F,G)=0$. Then $\kappa_{\mathrm{cut}}(N)=N-2$ for every $N\ge3$. Two cut sets always suffice: all cuts but the first, and all cuts but the second.
\item The converse of (a) fails: for every $k\ge1$ there are balanced functions on $2k+2$ bits with $d_C=0$ for all $|C|\le k$ and different rank $1$.
\end{enumerate}
\end{theorem}

Part (a) is a corollary of \cite[Theorem~4.11]{BBP} applied to the filtration sampled at the cut times. The smallest example for (c) has $N=4$ and truth tables $0000\,0011\,0101\,1111$ and $0000\,0101\,0011\,1111$. So the cut hierarchy has $N-2$ levels and the rank hierarchy $\lfloor N/2\rfloor$, and rank $k$ is strictly finer than $k$ cuts for $1\le k\le N-3$.

\subsection{The complexity of each level}

For functions given by circuits, rank-$0$ equality is equality of acceptance counts and so is $\CeqP$-complete, and full type equality is $\PS$-complete (Theorem~\ref{thm:hard}). The intermediate levels sit in an equality-counting hierarchy: put $\mathsf{E}_0=\Ptime$ and $\mathsf{E}_{k+1}=\CeqP^{\mathsf{E}_k}$. Since $\CeqP^A\subseteq\PP^A$ for every oracle $A$, $\mathsf{E}_k$ is contained in level $k$ of the counting hierarchy $\mathsf{C}_0\mathsf{P}=\Ptime$, $\mathsf{C}_{k+1}\mathsf{P}=\PP^{\mathsf{C}_k\mathsf{P}}$.

\begin{proposition}\label{prop:rankCH}
For fixed $k$, equality of rank $k$ for circuits lies in $\mathsf{E}_{k+1}$, hence in level $k+1$ of the counting hierarchy.
\end{proposition}

\begin{proof}
By induction on $k$; the case $k=0$ is a $\CeqP$ question. For $k\ge1$, two laws $P,Q$ on rank-$(k-1)$ paths are equal if and only if $\sum_x(P(x)-Q(x))^2=0$. Expanding over pairs of leaves, $2^{2N}$ times this sum equals
\[
 \sum_{\ell,\ell'}\Bigl([\pi_F(\ell)=\pi_F(\ell')]-2[\pi_F(\ell)=\pi_G(\ell')]+[\pi_G(\ell)=\pi_G(\ell')]\Bigr),
\]
where $\pi_F(\ell)$ is the sequence of rank-$(k-1)$ values of the subtrees of $F$ along the path to leaf $\ell$. Each bracket is a conjunction of $N+1$ equalities of rank $k-1$ between residual circuits, decidable in $\mathsf{E}_k$ by induction. So the sum is a $\GapP$ function relative to $\mathsf{E}_k$, and testing it for zero is in $\CeqP^{\mathsf{E}_k}=\mathsf{E}_{k+1}$.
\end{proof}

The same argument places cut equivalence.

\begin{proposition}\label{prop:kcut-Ek}
For fixed $k$ and a given set $C$ of $k$ cuts, deciding $d_C(F,G)=0$ for circuits lies in $\mathsf{E}_{k+1}$.
\end{proposition}

\begin{proof}
For $k=0$ this is equality of acceptance counts, a $\CeqP$ question. For $k\ge1$ let $t=\min C$ and let $C'$ be the other cuts, shifted by $t$. The $C$-types of $F$ and $G$ agree iff the multisets of $C'$-types of the residuals $F_p$ and $G_p$, $p\in\{0,1\}^t$, agree, that is, iff
\[
 \sum_{p,q\in\{0,1\}^t}\Bigl([F_p\eqr{C'}F_q]-2[F_p\eqr{C'}G_q]+[G_p\eqr{C'}G_q]\Bigr)=\sum_\tau\bigl(c_F(\tau)-c_G(\tau)\bigr)^2
\]
vanishes, where $c_F(\tau)$ is the number of $p$ with $C'$-type $\tau$ for $F_p$. Each bracket is a $(k-1)$-cut equivalence of residual circuits, in $\mathsf{E}_k$ by induction, so the sum is a $\GapP^{\mathsf{E}_k}$ function and its zero test is in $\mathsf{E}_{k+1}$.
\end{proof}

For $k=1$ this is the bound $\CeqP^{\CeqP}$ of Theorem~\ref{thm:onecut}(a).

By Theorem~\ref{thm:K} the levels stop at $\lfloor N/2\rfloor$, where the problem is $\PS$-complete. Whether the two upper bounds are tight was open (Problem~\ref{pr:levels} and Conjecture~\ref{conj:cuts}), and we expected a negative answer for ranks, because the path of conditional means exposes the structure of each residual. Kuosa~\cite[Thms.~1 and~7, Sec.~7.2]{Kuosa} announces that both are tight: for every fixed $k\ge1$, equivalence under $k$ given cuts, equality of the $C$-types for all sets $C$ of at most $k$ cuts, and equality of rank $k$ are each $\mathsf{E}_{k+1}$-complete under deterministic polynomial-time many-one reductions. At $k=1$ the first statement says that single-cut equivalence (Section~\ref{sec:counting}) is complete for $\CeqP^{\CeqP}$, which equals $\CeqP^{\PP}$.

\section{What the distance measures}\label{sec:uses}

\subsection{Interaction}\label{sec:interaction}

An \emph{online game} has positions $1,\dots,n$, each held by Nature, which plays a fair bit, or by a prover, who plays a bit as a function of the earlier ones. A public-coin interactive proof with a fixed message schedule is such a game followed by a verdict. The basic observation is that a causal coupling can play the prover: if the two tapes hold masks $x,y$ at prover positions, the difference $x\oplus y=e$ is chosen from the past, exactly as a prover's message is. If the checks of the protocol are affine in the messages for each fixed public tape, each of the two programs can compute its own share of every check, and agreement of the two programs is the verdict.

The cleanest form of this uses stochastic satisfiability. For a stochastic 3-CNF with a power-of-two number of clauses, let $v$ be the largest expected fraction of satisfied clauses over online strategies of the player.

\begin{proposition}[{\cite[Thm.~13.1]{CORE}}]\label{prop:ssat}
There are explicit balanced decision trees $F,G$ of logarithmic depth with
\[
 d(F,G)=\tfrac12-\tfrac14v .
\]
\end{proposition}

\begin{proof}[Idea]
Use two tape bits per variable. A Nature variable is $X_i$; a player variable is $X_i\oplus Y_i=e_i$, so the coupling chooses it online. After the play each tape draws a clause address and a random subset of the clause's three literals and computes the parity of its own shares of the selected literals; one side adds $1$. The resulting colours agree only when the addresses and subsets agree and the selected literals of a satisfied clause have odd parity, which happens for half the subsets. So the best colour agreement is $v/2$, and the address lemma gives $d=\frac12(1-\frac v2)$.
\end{proof}

The worked example of Section~\ref{sec:why} is the case of two clauses: the distance is $5/16$ if $u$ is chosen before $r$ arrives and $1/4$ if after. With the hardness of approximating stochastic satisfiability \cite{CFLS}, Proposition~\ref{prop:ssat} shows that distinguishing $d\le1/4$ from $d\ge1/4+\delta$ is $\PS$-complete for some absolute $\delta>0$.

A general version holds for every protocol.

\begin{theorem}[Value compiler {\cite[Thm.~8.1]{CORE}}]\label{thm:vc}
There is an absolute constant $b>0$ and a polynomial-time construction that maps a fixed-schedule public-coin protocol of value $v$, with a polynomial-size decision circuit, to two balanced programs with
\[
 d(F,G)=\tfrac14-b\,v .
\]
The tape consists of the transcript, a logarithmic-length selector and a fresh suffix; each output is the suffix bit addressed by the selector and one parity of the program's own transcript bits.
\end{theorem}

The construction uses a probabilistically checkable proof of proximity \cite{BGHSV} to make each test a single parity; an elementary version without proofs of proximity gives $d=\frac3{16}+\frac{1-v}{8M}$. With Shamir's protocol \cite{Shamir,Shen} this shows that separating two interior thresholds $\alpha<\beta$ is $\PS$-complete for polynomial-width programs that read their tape twice, while a single pass in time order makes the exact distance polynomial (Section~\ref{sec:order}).

\paragraph{Couplings computed by small circuits.} The coupling itself can carry computational content. Represent a coupling by circuits computing the flips $e_i(X_{<i})$, with a total gate budget $s$ given in unary; a single circuit with a time index and a masked prefix gives the same results if size is defined in that model. The size convention makes it a syntactic matter whether a witness is a legal coupling. Let $d_s(F,G)$ be the least disagreement over such couplings.

\begin{theorem}\label{thm:sizecoupling}
Given $(F,G,1^s)$ and thresholds $a<b$, decide whether $d_s(F,G)\le a$ or $d_s(F,G)\ge b$.
\begin{enumerate}[label=(\alph*),nosep]
\item If $b-a$ is at least an inverse polynomial, the problem is $\MA$-complete.
\item With arbitrary rational thresholds of polynomial bit length, it is $\NP^{\PP}$-complete.
\end{enumerate}
Hardness holds for balanced functions given by explicit decision trees of logarithmic depth, under polynomial-time reductions that preserve the promise.
\end{theorem}

\begin{proof}
\emph{Membership.} For (a), the witness is the coupling circuit; the verifier estimates its disagreement from $O((b-a)^{-2})$ independent runs. For (b), the witness is the coupling circuit, and a $\PP$ oracle compares its exact number of disagreeing tapes with $\lfloor 2^Na\rfloor$; this gives an $\NP^{\PP}$ language that extends the promise problem.

\emph{The reduction.} Start from a circuit $C(w,r)$ of fan-in two, where $w$ is chosen first and $r$ consists of independent fair bits, and put $p^*=\max_w\Pr_r[C(w,r)=1]$. Introduce a variable for each gate output, express the gate constraints by clauses of width at most three, and add the clause that the output is $1$. Pad to a power of two $M$ with tautologies and pad short clauses by repeating literals. Play the resulting stochastic 3-CNF in the order $w$, $r$, $z$, where the player chooses $w$, Nature chooses $r$, and the player chooses the gate values $z$ after seeing $r$. If $C(w,r)=1$ the true gate values satisfy every clause. If $C(w,r)=0$ every assignment violates some clause, and the true gate values violate only the output clause. A randomized early choice of $w$ is independent of $r$, so the optimal expected fraction of satisfied clauses is
\[
 v=1-\frac{1-p^*}M .
\]
Apply Proposition~\ref{prop:ssat}: $d(F,G)=\frac12-\frac v4=\frac14+\frac{1-p^*}{4M}$. Its lower bound holds for every causal coupling, so for every size-bounded one. For the upper bound, hard-wire an optimal $w$, compute the true gate values from the public bits $r$ for the later player flips, and copy every other bit, including the selectors and the suffix. This coupling has size bounded by a polynomial in $|C|$ that the reduction can compute; output that bound as $1^s$. Then
\[
 d_s(F,G)=\frac14+\frac{1-p^*}{4M}.
\]
Each program reads the selector, at most three transcript positions and one addressed suffix bit, so it is a balanced decision tree of logarithmic depth and polynomial size.

\emph{Hardness of (a).} For an $\MA$ verifier with completeness $2/3$ and soundness $1/3$, yes-instances have $d_s\le\frac14+\frac1{12M}$ and no-instances $d_s\ge\frac14+\frac1{6M}$; take the dyadic thresholds $a=\frac14+\frac3{32M}$ and $b=\frac14+\frac5{32M}$.

\emph{Hardness of (b).} Reduce from E-MAJSAT, which is $\NP^{\PP}$-complete \cite{LGM}: given $C(w,r)$ with $t\ge1$ fair bits $r$, decide whether some $w$ has $\Pr_r[C=1]>1/2$. Yes-instances have $p^*\ge\frac12+2^{-t}$ and no-instances $p^*\le\frac12$. Take $b=\frac14+\frac1{8M}$ and $a=b-\frac{2^{-t}}{4M}$.
\end{proof}

On the hard instances of Proposition~\ref{prop:ssat} the unrestricted distance is $\PS$-hard to approximate, while $d_s$ is in $\MA$ at inverse-polynomial gaps. So if near-optimal couplings for those instances could always be computed by circuits of polynomial size, then $\PS=\MA$ \cite[Sec.~13]{CORE}. In another direction, bounding the state that the coupling may carry across one cut turns the distance into one-way distributional communication complexity \cite[Prop.~4.1]{MEM}.

\subsection{Memory}\label{sec:memory}

Charge a program for the width of an ordered branching program that computes it in time order, and allow any causal recoding of its input for free. At a single cut time this has an exact answer.

\begin{proposition}[{\cite[Prop.~2.1]{MEM}}]\label{prop:cutwidth}
For a program $F$ and a cut $k$, the least distortion achievable by a program with $W$ states at time $k$ is
\[
 \min_{c_1,\dots,c_W}\ \E_u\min_{j\le W}d\bigl(F_u,c_j\bigr),
\]
over prefixes $u$ of length $k$ and types $c_j$ of residuals. At distortion zero the least width is the number of distinct residual types at time $k$, and one representative of the type of $F$ attains this at every cut simultaneously.
\end{proposition}

So exact memory under recoding is a property of the type, and approximate memory is a clustering problem in the space of residual types with the metric $d$. For random access the clustering can be solved exactly. Let $\mathrm{INDEX}_m$ read $m=2^k$ data bits and then a $k$-bit address, and output the addressed bit.

\begin{theorem}[{\cite[Thms.~3.1--3.2]{MEM}}]\label{thm:index}
For every layer the least width of a program that computes $\mathrm{INDEX}_m$ up to causal recoding has a closed form. The peak memory is $c\,m+\log_2m+O(1)$ bits with $c=0.42842990\ldots$, and it falls to $h\,m+o(m)$ bits with $h=0.37527775\ldots$ if the mean error may tend to zero. For every fixed distortion, a finite rate--distortion problem on blocks of $B$ data bits gives the optimal memory rate to within $1/B$.
\end{theorem}

Without recoding, $\mathrm{INDEX}_m$ needs $m$ bits. The recoding saves a constant fraction because the address tree can be relabelled differently after each data word, so data words that differ by an automorphism of the address tree need not be distinguished. The same question can be asked for functions given by their algebraic normal form over $\F_2$ in a fixed order. For quadratics the least exact width at every layer is computable in polynomial time, the worst case on $N$ bits is $\lfloor(N+3)/2\rfloor$ states, and a bilinear form of rank $r$ in block order needs exactly $r+1$ states, against $2^r$ without recoding. For cubics the least width at one cut is $\sharpP$-hard and the peak width is $\NP$-hard to approximate within a factor $2^{cN}$, while under arbitrary width caps the least error is computable to every fixed additive accuracy in polynomial time, by the causal junta theorem for cubics; at error $c\,2^{-\log^*N}$ it is $\PS$-complete with a single state after the first bit {\cite[Sec.~5]{MEM}}.

\subsection{Revelation and commitment}\label{sec:energy}

How far apart two balanced computations can be is governed by their energy profiles.

\begin{theorem}[{\cite[Thm.~4.1]{QUAD}}]\label{thm:energy}
Let $F,G$ be balanced with energy profiles $v,w$, and put $\eta=\sum_i\min(v_i,w_i)$. Then
\[
 \frac{\eta^3}{64N}\ \le\ 1-2d(F,G)\ \le\ \sum_{i=1}^N\sqrt{v_iw_i}.
\]
In particular $d(F,G)=1/2$ exactly when the two profiles have disjoint supports.
\end{theorem}

\begin{proof}[Idea]
Under any causal coupling the next bits are fair given the joint past, so martingale increments at different times are uncorrelated, and the correlation $\E[(-1)^{F(X)+G(Y)}]$ is a sum of same-time products; Cauchy--Schwarz gives the upper bound. For the lower bound, align the two martingales at a single random time, chosen online with probability proportional to the product of the current increments, and use independent bits otherwise.
\end{proof}

The upper bound is the reason the dictators of Example~\ref{ex:dict} are at distance $1/2$: their profiles are concentrated at different times. The lower bound gives a test: since the profiles can be estimated by sampling, distinguishing $d=0$ from $d\ge\frac12-\frac1{256N}$ is in $\BPP$ for balanced circuits, and in deterministic polynomial time for explicit decision trees.

The lower bound loses a factor $1/N$ because it spreads the alignment over all times. Aligning the two martingales at one time step loses nothing when the two programs share a step that carries a lot of energy. Write $a_i^F$ for the increments of $F$ and $a_i^G$ for those of $G$.

\begin{proposition}\label{prop:onestep}
For balanced $F$ and $G$,
\[
 1-2d(F,G)\ \ge\ \max_i\ \E|a_i^F|\;\E|a_i^G|\ \ge\ \max_i\ v_i(F)\,v_i(G).
\]
\end{proposition}

\begin{proof}
Fix $i$. Use independent tapes before time $i$. At time $i$, choose $Y_i=X_i$ or $Y_i=1-X_i$ so that the increment of $m_F$ along $X$ and the increment of $m_G$ along $Y$ have product $|a_i^F(X_{<i})|\,|a_i^G(Y_{<i})|$; this choice uses only the two pasts. Use independent bits after time $i$. Under any causal coupling each next bit is fair given the joint past, so increments of the two martingales at different times are uncorrelated, and the correlation $\E[(-1)^{F(X)+G(Y)}]$ is the product of the initial means, which is $0$, plus the sum over times of the expected products of same-time increments. Before and after time $i$ the tapes are independent, so only time $i$ contributes, and it contributes $\E|a_i^F|\,\E|a_i^G|$ because $X_{<i}$ and $Y_{<i}$ are independent and uniform. The disagreement of this coupling is half of one minus the correlation. Finally $\E|a_i|\ge\E a_i^2=v_i$ since $|a_i|\le1$.
\end{proof}

If $F$ and $G$ both have energy at least $c$ at some common time, Proposition~\ref{prop:onestep} gives $1-2d(F,G)\ge c^2$, a constant, where Theorem~\ref{thm:energy} gives order $c^3/N$. The case $G=1-F$ is the one that matters for revelation. A program and its complement have the same profile, since $|a_i^{1-F}|=|a_i^F|$, and Theorem~\ref{thm:energy} says only that $d(F,1-F)\le\frac12-\frac1{128N}$. Proposition~\ref{prop:onestep} says more.

\begin{corollary}\label{prop:complement}
For balanced $F$, $1-2d(F,1-F)\ge\max_i(\E|a_i|)^2\ge\max_iv_i(F)^2$. In particular $d(F,1-F)\ge\frac12-\eta$ forces $v_i(F)\le\sqrt{2\eta}$ for every $i$: a program far from its complement must reveal its output gradually.
\end{corollary}

The converse fails. Let $F$ read a uniform address of $a$ bits and output the addressed one of $K=2^a$ later data bits. Each data position carries energy $1/K$, yet flipping every data bit recodes $F$ to its complement, so $d(F,1-F)=0$.

\begin{remark}
The same martingale bookkeeping gives a short proof of the jump lemma behind the Cleve--Impagliazzo attack on coin flipping: a martingale from $1/2$ to $\{0,1\}$ in $n$ steps makes, with probability at least $0.165$, a jump of size $1/(32\sqrt n)$ \cite{CI}. The argument (second moment of the quadratic variation) does not use couplings and is probably folklore. Couplings do not model a cheating coalition directly: every causal recoding preserves the uniform law of the tape, so $\Pr[F(Y)=1]=\Pr[F(X)=1]$ for every coupling, whatever set of times it acts on. Problem~\ref{pr:coalition} states a model in which the coalition overwrites its bits.
\end{remark}

\subsection{Adapted transport and its computation}\label{sec:aot}

For processes on general filtrations, adapted Wasserstein distances metrize the topologies that make optimal stopping, utility maximization and hedging continuous \cite{BBBE,BBBE2,BBP}. Algorithms compute them by backward induction on scenario trees \cite{PP,EP,Moulos}. Two companion papers carry the hardness results into this setting: for Markov chains, couplings that are themselves Markovian can be exponentially slower than the mixing time, and deciding which case holds is $\PS$-complete~\cite{MC}; for two assets with known binomial price laws, the robust price bounds of an exchange option are $\PS$-hard to approximate even when each asset is almost a Markov chain~\cite{EX}. Our setting is the special case of the dyadic filtration with a single terminal value, and the results below answer a question these methods leave open: how hard the computation is when the trees are described succinctly. The answer depends on the description. When the process has few states in time order, the dynamic program over pairs of states is polynomial (Theorem~\ref{thm:obdd}); this covers Markov chains. When the description reads its randomness out of order, or is a small circuit or a cubic polynomial, the exact problem is $\PS$-complete.

\section{The complexity map}\label{sec:map}

Table~\ref{tab:map} summarizes this section. Throughout, $N$ is the tape length and is polynomial in the input length.

\subsection{Reading order}\label{sec:order}

\begin{theorem}\label{thm:obdd}
For two programs given explicitly as OBDDs that read the tape in time order, of widths $W_F$ and $W_G$, $d(F,G)$ is computable exactly with $O(NW_FW_G)$ arithmetic operations on $O(N)$-bit integers. The least width at level $i$ over the type of $F$ equals the number of distinct residual types at time $i$, and the canonical form attains it at every level.
\end{theorem}

\begin{proof}
A residual $F_u$ depends only on the state reached after $u$, so the recursion of Lemma~\ref{lem:basic}(c) runs over pairs of states, level by level. An automorphism maps the subtrees at depth $i$ bijectively onto themselves and preserves their types, so non-isomorphic residuals stay distinct; in the canonical form, isomorphic residuals are equal.
\end{proof}

In streaming terms, programs with $s$ bits of memory that read in time order have exact distance in time $4^sN$. The zero test for trees given by directed acyclic graphs, and more generally by linear straight-line tree grammars, is the isomorphism problem for compressed unordered trees, which Lohrey, Maneth and Peternek solve in polynomial time; for nonlinear grammars they prove it $\PS$-hard \cite{LMP}. The hardness results show that leaving the time order is what costs.

For an OBDD that reads in another order and a time $i$, call a past bit \emph{pending} if the program reads it after the first future bit, and a future bit \emph{early} if the program reads it before the last past bit.

\begin{theorem}\label{thm:order}
\begin{enumerate}[label=(\alph*),nosep]
\item For explicit OBDDs of width $W$ in any order: if at every time there are $O(\log N)$ pending past bits or $O(1)$ early future bits, exact distance is computable in polynomial time; with at most $\log\log N+O(1)$ early future bits, in quasi-polynomial time.
\item There are orders that move only $O(\log N)$ variables to the front for which distinguishing $d=0$ from $d\ge1/N$ is $\PS$-complete for balanced OBDDs of polynomial width.
\item There are fixed $0<\alpha<\beta<1/4$ such that separating $d\le\alpha$ from $d\ge\beta$ is $\PS$-complete for balanced polynomial-width programs that read the tape twice in time order {\cite[Cor.~11.1]{CORE}}.
\item The same fixed interior gap is $\PS$-complete for one-pass programs that read a shared selector of $O(\log N)$ bits first and the rest in time order, and exact distance is polynomial when the selector has $O(1)$ bits {\cite[Cor.~11.2]{CORE}}.
\item For balanced polynomial-width OBDDs that read in reverse time order, distinguishing $d=0$ from $d\ge\gamma$ is $\PS$-complete for every fixed $\gamma<\frac12$; and when $d=0$ is promised, deciding whether an optimal coupling copies or flips the first bit is $\PS$-complete {\cite[Thm.~11.4]{CORE}}. At logarithmic width the exact distance is computable in polynomial time {\cite[Prop.~11.5]{CORE}}.
\end{enumerate}
\end{theorem}

Parts (a) and (b) are proved in Appendix~\ref{app:proofs}. Theorem~\ref{thm:obdd} and part (d) give the two sides of the change with read order. Part (d) is an existence result for one specified order. Exact distance is polynomial with a constant number of early selector bits and, by part (a), quasi-polynomial up to $\log\log N+O(1)$ early bits; between that and $O(\log N)$ the complexity is open. Part (a) bounds the number of distinct residuals at each time by $\min(W2^{|D_i|},W^{2^{|E_i|}})$, where $D_i$ and $E_i$ are the pending and early sets. Part (b) takes the hard decision trees of Theorem~\ref{thm:hard} and reads the selector first. This changes the order in which a program reads its tape, not the time order that the coupling must respect, so the coupling still learns the selector only after the protocol.

\subsection{Hardness and the gap window}

\begin{theorem}[{\cite[Thm.~3.1]{CORE}}]\label{thm:hard}
\begin{enumerate}[label=(\roman*),nosep]
\item Fix $0<\gamma<1/2$. Distinguishing $d=0$ from $d\ge\gamma$ is $\PS$-complete for balanced functions given as polynomials over $\F_2$ with polynomially many monomials and degree $O_\gamma(\log^*N)$; in particular for polynomial-size $\mathsf{AC}^0[2]$ circuits.
\item Distinguishing $d=0$ from $d\ge1/N$ is $\PS$-complete for explicit decision trees of depth $O(\log N)$.
\end{enumerate}
\end{theorem}

The proof builds a public-coin protocol for quantified Boolean formulas with perfect completeness in which, for each fixed public tape, the accepting prover transcripts form an affine space. The quantifier step checks a scaled identity $t=sh$ with one random field point. In the two programs the prover's words are the differences of masks, and affinity lets each program compute its own share of each check. Part (i) compresses the resulting colours with iterated fingerprints; part (ii) reads one random entry through the address lemma.

For circuits the gap can be pushed close to its maximum.

\begin{proposition}[{\cite[Thm.~14.2]{CORE}}]\label{prop:D}
For every fixed $\lambda>\frac12$, distinguishing $d=0$ from $d\ge\frac12-\frac\lambda N$ is $\PS$-complete for exactly balanced polynomial-size circuits on $N$ bits, and for polynomial-size $\mathsf{AC}^0[2]$ circuits.
\end{proposition}

The proof repeats the address construction. Let $A_\ell(P)$ run $P$ on $\ell$ consecutive blocks and output the bit of a fresh suffix of $2^\ell$ bits addressed by the $\ell$ results. Under any causal coupling the two addresses agree with probability at most $(1-d(P,Q))^\ell$, so by Lemma~\ref{lem:address}
\[
 d\bigl(A_\ell(P),A_\ell(Q)\bigr)=\tfrac12\bigl(1-(1-d(P,Q))^\ell\bigr)
\]
\cite[Lemma~14.1]{CORE}. One round with $\ell\approx2\log_2n$ turns the gap $\frac14$ of Theorem~\ref{thm:hard}(i) on $n$ bits into $\frac12-n^{-0.83}$. A second round with $b\approx2\log_2$ of the new length makes the addresses agree with probability at most $(1+o(1))2^{-b}$, while the suffix of $2^b$ bits is almost the whole tape; so $\frac12-d\le(1+o(1))/(2N)$.

Together with the energy test of Section~\ref{sec:energy} this fixes the scale: for balanced circuits, deciding $d=0$ against $d\ge\frac12-\frac\lambda N$ is $\PS$-complete for every $\lambda>\frac12$ and in $\BPP$ for $\lambda=\frac1{256}$. The query model reaches the same scale, unconditionally: with a constant $\frac9{16}$ in place of $\frac12$ in~\cite{RANK}, and with $\frac12$ itself in~\cite{TOS}, as described after Theorem~\ref{thm:query-linear}. The energy test needs only polynomially many evaluations, and the hardness above is computational and gives no query lower bound. Random colourings give an unconditional lower bound at $\frac12-O(N^{-1/2})$, and one round of the address amplification applied to them gives $\frac12-O(1/N)$.

\begin{theorem}[{\cite[Thm.~7.1]{RANK}}]\label{thm:query}
For all sufficiently large $N$, any classical randomized query algorithm that accepts balanced $F,G$ on $N$ bits with probability at least $2/3$ when $d(F,G)=0$ and rejects with probability at least $2/3$ when $d(F,G)\ge\frac12-12/\sqrt N$ makes at least $2^{N/4}$ queries on some input.
\end{theorem}

The hard instances colour the $2^n$ prefixes with $K$ colours and output the suffix bit addressed by the colour. Yes-instances are $F_a$ and $F_{a\circ\sigma^{-1}}$ for a random colouring $a$ and a random automorphism $\sigma$; no-instances use two independent colourings. Telling them apart requires querying some prefix $x$ on one side and $\sigma(x)$ on the other. The indistinguishability step is standard for isomorphism testing \cite{AB,HLM,BFNR}. What is particular here is that the group has $2^{2^n-1}$ elements, so the separation of the no-instances needs a separate argument: independent colourings agree on at most a $12/\sqrt K$ fraction of prefixes under every automorphism, by a Chernoff bound over blocks of about $\sqrt K$ leaves and a union bound over block permutations. Since some automorphism achieves agreement of order $1/\sqrt K$, this family alone stops at $N^{-1/2}$. Amplifying it as in Proposition~\ref{prop:D}, with a suffix of any length $S$ and the address read from $\lfloor\log_2S\rfloor$ or $\lfloor\log_2S\rfloor+1$ blocks, breaks this barrier: a query to the amplified pair costs $O(\log N)$ queries to the colourings, and the addresses agree with probability at most $\frac98(1+\eps)^{\ell+1}/S$, where $\eps=1-2d$ of the colourings.

\begin{theorem}[{\cite[Thm.~7.8]{RANK}}]\label{thm:query-linear}
For every fixed $\lambda>\frac9{16}$ there is $c>0$ such that for all sufficiently large $N$, any randomized query algorithm that distinguishes $d(F,G)=0$ from $d(F,G)\ge\frac12-\frac\lambda N$ for balanced $F,G$ on $N$ bits with error at most $\frac13$ makes at least $2^{cN/\log_2N}$ queries on some input. For $\lambda>\frac12$ the same holds for infinitely many $N$.
\end{theorem}

\paragraph{The constant $\frac12$ in the query model.} A later manuscript~\cite{TOS} lowers $\frac9{16}$ to $\frac12$ and shows that $\frac12$ is the exact threshold for a class of functions. Call a balanced $F$ \emph{single-jump} if the conditional mean of its output stays at $\frac12$ until a time that is determined by the bits read before it, and at that time jumps to the output itself; the programs built by the address lemma are of this kind. Let $F$ be single-jump and $G$ balanced, and consider distinguishing $d(F,G)=0$ from $d(F,G)\ge\frac12-\frac\lambda N$. For every fixed $\lambda<\frac12$ there is a non-adaptive tester with $O_\lambda(N^2)$ classical queries, or $O_\lambda(N)$ quantum queries, when $F$ is known, and polynomially many non-adaptive classical queries suffice when both functions are given as oracles; at $\lambda=\frac12$ the number of queries is still polynomial. For every fixed $\lambda>\frac12$ there are single-jump functions $F$, computed by chronological OBDDs of polynomial size, for which every adaptive classical or quantum algorithm needs $2^{\Omega_\lambda(N/\log N)}$ queries even when $F$ is given in full; and when both functions are oracles, classical algorithms need $2^{\Omega_\lambda(N)}$ queries, even if both are single-jump \cite[Thms.~1, 2]{TOS}. So the conclusion of Theorem~\ref{thm:query-linear} holds for every $\lambda>\frac12$, with a bound exponential in $N$. For an arbitrary balanced reference $F$ the upper bound holds below a threshold $N\kappa(F)/2$, where $\kappa(F)$ is the value of an optimal stopping problem on the conditional means of $F$ and is computable in polynomial time for chronological OBDDs \cite[Thm.~4]{TOS}. The energy test covers every reference for $\lambda<\frac1{128}$, so for unrestricted references the threshold constant lies between $\frac1{128}$ and $\frac12$.

\subsection{Low degree}\label{sec:lowdeg}

Polynomials over $\F_2$ give a family of representations in which the degree is the only parameter.

\paragraph{Degree two.} Every quadratic has a causal normal form: a list of disjoint products $x_jx_i$, $j<i$, ordered by decreasing later variable $i$, followed by a dictator or a constant. Comparing normal forms decides $d=0$ exactly in polynomial time, and separately the value $d$ has a deterministic fully polynomial relative approximation scheme \cite[Thm.~2.1]{QUAD}. The packing numbers are known up to constants \cite[Thms.~3.1 and~3.3]{QUAD}: for $k\ge0$, the largest family of balanced quadratics on $n$ ordered bits with pairwise distance at least $\delta$ has size $\Theta(n^{2k+1})$ for $\frac38 2^{-k}<\delta\le\frac12 2^{-k}$ and $\Theta(n^{2k+2})$ for $\frac14 2^{-k}<\delta\le\frac38 2^{-k}$, and it is exactly $n$ for $\frac38<\delta\le\frac12$. If the coefficients of a balanced family $H_c$, $c\in\F_2^m$, have degree at most $D$ in the label and the gap exceeds $2^{-k-1}$ with $k\ge1$, then $m\le\min\bigl(2^k-1,\frac{k^2+3k-2}2\bigr)D$ for every tape length.

\paragraph{Degree three.}
\begin{theorem}[{\cite[Thms.~1.1, 6.1, 12.1, Cor.~12.7, Props.~12.8, 13.3]{CUB}}]\label{thm:cubic}\leavevmode
\begin{enumerate}[label=(\alph*),nosep]
\item The exact zero test, deciding $d=0$, is $\PS$-complete for balanced cubics, even when every variable occurs in constantly many monomials.
\item There is an absolute $c>0$ such that distinguishing $d=0$ from $d\ge c\,2^{-\log^*(N+2)}$ is $\PS$-complete for balanced cubics with polynomially many monomials.
\item For every $\eps>0$ there is $K_3(\eps)$ such that every cubic on $N$ ordered bits, for any $N$, is within causal distance $\eps$ of a function of $K_3(\eps)$ of its time positions. Consequently $d(P,Q)$ for explicit cubics can be approximated to within $\eps$ in deterministic time $(N+2)^{O(K)}2^{2^{O(K)}}$, $K=K_3(\eps/8)$.
\item $K_3(\eps)$ is not bounded by any tower of exponentials of fixed height in $1/\eps$.
\end{enumerate}
\end{theorem}

So for degree three the zero test and the gap $c\,2^{-\log^*N}$ are $\PS$-complete, every fixed gap is in $\Ptime$, and fixed-gap $\PS$-hardness would give $\Ptime=\PS$. Gaps that tend to zero more slowly than $2^{-\log^*N}$ are open (Problem~\ref{pr:degree}). Part (b) compresses a vector of quadratics into one cubic by repeated passes, each folding a word of degree two into a one-bit accumulator of degree three; each pass halves the gap, and $\log^*$ passes suffice. Part (c) cuts the tape from the right into windows of slightly more than a threshold strength, where the strength of a cubic is the least number of products of a linear and a quadratic form that represent it modulo quadratics. Inside a window of high strength the structure theorem of Haramaty and Shpilka for biased cubics \cite{HS} makes the cubic sign nearly independent of any shallow quadratic decision tree, so the coupling can flip the discrepancy with probability at least $1/4$ while it keeps a bounded vector of quadratic tags. After $k$ windows the remaining discrepancy is at most $(3/4)^k$. The algorithm then samples a binary subtree that branches only at a bounded set of times, computes the law of its type with Viola's generator for degree three \cite{Viola}, and solves a finite transport problem.

Several finer results map the region between (b) and (c). Every fixed gap is in $\Ptime$ for cubics with bounded occurrence, by a direct derivative coupling \cite[Thm.~7.1, Cor.~7.2]{CUB}, and for cubics multi-affine in three consecutive time blocks, which are within $\eps$ of $O((1+\log(1/\eps))^5)$-juntas \cite[Thm.~4.1, Cor.~5.1]{CUB}; in the latter class the exact distance is $\sharpP$-hard \cite[Cor.~4.2]{CUB}. Constructions that fold a word into a scalar accumulator and forget the old word lose a Fibonacci factor per fold, with sharp base $(1+\sqrt5)/4$ \cite[Thm.~8.1]{CUB}, which explains why the construction of (b) needs persistent structure. For families $H_c=A+\sum_ic_iP_i$ with arbitrary cubics $P_i$, a minimum distance $\delta$ bounds the label dimension $m$ in terms of $\delta$ alone \cite[Thm.~14.1]{CUB}. The proof gives, at each fixed accuracy $\eps$, a linear sketch $L$ of the label, a bounded set $S$ of time positions and one decoder $J$ with $\E_c\,d(H_c,J(Lc,\cdot|_S))\le\eps$ for a uniform label $c$. A guarantee for every label is impossible: for $H_c=\sum_ic_iy_i$, distinct basis labels are dictators at distance $1/2$, and two of them share a sketch once $m>2^{\operatorname{rank}L}$. The junta theorem extends to vectors of cubics of bounded dimension \cite[Thm.~15.1, Cor.~15.2]{CUB}, which places in $\Ptime$ the bounded-dimension version of the constant-gap problem that is $\PS$-hard for vectors of quadratics of polynomial dimension.

\paragraph{Degree four.} A field accumulator of degree three can be multiplied once more at the end, and the gap improves to $c_4(3/8)^{T(N)}$, where $T$ counts iterations of the function $\log^*$ \cite[Thm.~1.1]{CUB}. Whether every fixed gap is in $\Ptime$ for quartics is open.

\subsection{Counting: one cut}\label{sec:counting}

With a single cut at time $t$, the coupling may rearrange whole suffixes, so single-cut equivalence asks whether the multisets of subtree weights $\{\!\{f(p)\}\!\}_{p\in\{0,1\}^t}$ and $\{\!\{g(p)\}\!\}$ coincide, where $f(p)$ counts the accepting suffixes of $F$ after $p$. This is the cleanest test of how far the counting hierarchy reaches.

\begin{theorem}[{\cite[Thms.~6.2, 6.4, Cor.~6.5, Sec.~6.2]{RANK}}]\label{thm:onecut}
\begin{enumerate}[label=(\alph*),nosep]
\item Single-cut equivalence of circuits is $\CeqP$-hard, already for $t=1$ and balanced functions, and lies in $\CeqP^{\CeqP}$.
\item For circuits it is in $\CeqP$, hence $\CeqP$-complete, if $t=O(\log N)$ or $N-t=O(\log N)$.
\item As a function of the two truth tables, with $T=2^t$ prefixes and $R=2^{N-t}$ suffixes, single-cut equivalence has threshold degree exactly $2d_0(T,R)$, where $d_0$ is the least number of power sums that determine a multiset of $T$ values in $\{0,\dots,R\}$; when both sides of the cut have length $n$ this lies between $2^{n/2}/\sqrt n$ and $O(2^{n/2}\sqrt n)$. Hence there is an oracle relative to which single-cut equivalence is not in $\PP$.
\item For explicit decision trees of logarithmic depth, the exact single-cut distance is $\mathsf{FP}^{\sharpP}$-complete under polynomial-time Turing reductions, and hardness holds already for balanced trees.
\end{enumerate}
\end{theorem}

Part (a) uses the identity $\sum_{p,q}\bigl([f(p)=f(q)]-2[f(p)=g(q)]+[g(p)=g(q)]\bigr)=\sum_v(c_f(v)-c_g(v))^2$, where $c_f(v)$ counts the prefixes $p$ with $f(p)=v$. Part (b) uses power sums with Newton's identities, or Lagrange indicators on a small range. Part (c) shows that no relativizing argument puts the general problem in $\CeqP$, $\mathrm{co}\CeqP$ or $\PP$; the class-level separation of $\CeqP^{\CeqP}$ from $\PP$ relative to an oracle already follows from Beigel's oracle \cite{Beigel}, and the new content is the exact degree. The lower bound on $d_0$ is a counting argument and the upper bound uses the Borwein--Erd\'elyi--K\'os bound on the multiplicity of a zero at $1$ \cite{BEK}. The membership half of (d) enumerates the polynomially many possible conditional probabilities of a tree of logarithmic depth. For circuits it does not extend directly: if the second program accepts exactly $j$ suffixes after every prefix, the scaled distance is $D(j)=\sum_p|f(p)-j|$, and $\frac12(T+D(j)-D(j+1))$ counts the prefixes with $f(p)>j$, a majority-type count over prefixes. The upper bound of part (a) is announced to be tight: single-cut equivalence of circuits is complete for $\CeqP^{\CeqP}$, even when the two sides of the cut have equal length \cite[Thm.~1]{Kuosa}; see Problem~\ref{pr:mse}.

\begin{table}[tp]
\centering\small
\begin{tabular}{>{\raggedright}p{0.34\textwidth}>{\raggedright}p{0.2\textwidth}>{\raggedright}p{0.22\textwidth}p{0.12\textwidth}}
\toprule
Representation & Question & Status & Where\\
\midrule
Two explicit OBDDs in time order & exact & polynomial time & Thm.~\ref{thm:obdd}\\
OBDDs, $O(1)$ early future bits & exact & polynomial time & Thm.~\ref{thm:order}\\
OBDDs, $O(\log N)$ bits read first & $0$ vs.\ $1/N$ & $\PS$-complete & Thm.~\ref{thm:order}\\
One pass, $O(\log N)$ selector bits first & fixed $\alpha$ vs.\ $\beta$ & $\PS$-complete & Thm.~\ref{thm:order}\\
Two-pass programs & fixed $\alpha$ vs.\ $\beta$ & $\PS$-complete & Thm.~\ref{thm:order}\\
OBDDs in reverse time order & $0$ vs.\ $\gamma<\frac12$ & $\PS$-complete & Thm.~\ref{thm:order}\\
Same, $d=0$ promised & first optimal move & $\PS$-complete & Thm.~\ref{thm:order}\\
Reverse OBDDs, width $O(\log N)$ & exact & polynomial time & Thm.~\ref{thm:order}\\
Decision trees of depth $O(\log N)$ & $0$ vs.\ $1/N$ & $\PS$-complete & Thm.~\ref{thm:hard}\\
Decision trees of depth $O(\log N)$ & $0$ vs.\ constant & open & Problem~\ref{pr:dt}\\
Decision trees of depth $O(\log N)$ & $\le\frac14$ vs.\ $\ge\frac14+\delta$ & $\PS$-complete & Prop.~\ref{prop:ssat}\\
Sparse polynomials of degree $O(\log^*N)$ & $0$ vs.\ $\gamma<\frac12$ & $\PS$-complete & Thm.~\ref{thm:hard}\\
Balanced circuits & $0$ vs.\ $\frac12-\frac\lambda N$, $\lambda>\frac12$ & $\PS$-complete & Prop.~\ref{prop:D}\\
Balanced circuits & $0$ vs.\ $\frac12-\frac1{256N}$ & $\BPP$ & Thm.~\ref{thm:energy}\\
Balanced, black-box & $0$ vs.\ $\frac12-\frac{12}{\sqrt N}$ & $\ge2^{N/4}$ randomized queries & Thm.~\ref{thm:query}\\
Balanced, black-box & $0$ vs.\ $\frac12-\frac\lambda N$, $\lambda>\frac9{16}$ & $\ge2^{\Omega(N/\log N)}$ randomized queries & Thm.~\ref{thm:query-linear}\\
Balanced, black-box & $0$ vs.\ $\frac12-\frac\lambda N$, $\lambda>\frac12$ & $\ge2^{\Omega(N)}$ randomized queries & \cite{TOS}\\
Single-jump reference, black-box & $0$ vs.\ $\frac12-\frac\lambda N$, $\lambda\le\frac12$ & polynomially many queries & \cite{TOS}\\
Quadratics & $d=0$ & polynomial time & Sec.~\ref{sec:lowdeg}\\
Quadratics & relative approx.\ of $d$ & FPTAS & Sec.~\ref{sec:lowdeg}\\
Cubics, bounded occurrence & $d=0$ & $\PS$-complete & Thm.~\ref{thm:cubic}\\
Cubics & $0$ vs.\ $c\,2^{-\log^*N}$ & $\PS$-complete & Thm.~\ref{thm:cubic}\\
Cubics & $d$ to additive fixed $\eps$ & polynomial time & Thm.~\ref{thm:cubic}\\
Three-block cubics & exact value & $\sharpP$-hard & Sec.~\ref{sec:lowdeg}\\
Quartics & $0$ vs.\ $c_4(3/8)^{T(N)}$ & $\PS$-complete & Sec.~\ref{sec:lowdeg}\\
Circuits, rank $k$ equality & exact & in $\mathsf{E}_{k+1}$; complete by~\cite{Kuosa} & Prop.~\ref{prop:rankCH}\\
Circuits, $k$ cuts & zero test & in $\mathsf{E}_{k+1}$; complete by~\cite{Kuosa} & Prop.~\ref{prop:kcut-Ek}\\
Size-$s$ couplings & $d_s\le a$ vs.\ $\ge b$ & $\MA$- or $\NP^{\PP}$-complete & Thm.~\ref{thm:sizecoupling}\\
Circuits, one cut & zero test & $\CeqP$-hard, in $\CeqP^{\CeqP}$ & Thm.~\ref{thm:onecut}\\
Decision trees of depth $O(\log N)$, one cut & exact value & $\mathsf{FP}^{\sharpP}$-complete & Thm.~\ref{thm:onecut}\\
\bottomrule
\end{tabular}
\caption{The complexity map. $\mathsf{E}_k$ is the equality-counting hierarchy of Section~\ref{sec:structure}. All exact problems about $d$ are in $\PS$. The completeness results of~\cite{Kuosa} are quoted as announced.}\label{tab:map}
\end{table}

\section{The framework across complexity theory}\label{sec:survey}

This section collects what the framework gives outside the five companion papers. Each subsection states the main results of one or two papers in the notation of this paper, with theorem-level pointers; the proofs, and machine checks of the small cases, are in those papers; Section~\ref{sec:highlights} says which of them are public. Table~\ref{tab:survey} at the end gives one line per area.

\paragraph{A tool to start with.} Most reductions in this section go through the address lemma (Lemma~\ref{lem:address}). Suppose two programs compute labels in $[K]$ on their prefixes. Give both tapes $K$ fresh suffix bits and let each program output the suffix bit at its own label. Equal labels can be matched perfectly by copying the suffix. Conditional on two different labels, the later addressed bit is still fair given the joint past, so every causal coupling disagrees there with probability $\frac12$. Consequently
\[
 d(F,G)=\tfrac12(1-p^*),\qquad p^*=\max_{\text{prefix couplings}}\Pr[\text{labels agree}].
\]
To use it, identify an online label-agreement game whose optimal agreement $p^*$ encodes the quantity of interest. The construction adds $K$ tape bits, so it is a polynomial-time reduction when the labels take polynomially many values, that is, have $O(\log N)$ bits. Longer labels must first be compressed, for instance by a fingerprint whose collision probability is bounded under every causal coupling, and the gap shrinks by the collision probability. Proposition~\ref{prop:ssat} is an example: the label is a clause address, a subset of its literals and the parity of the program's own shares.

\subsection{Statistical zero knowledge and the cut hierarchy}

The cut distances $d_C$ of Section~\ref{sec:invariants} run from total variation, at $C=\varnothing$, to $d$, at all $N-1$ cuts. At the first end the gap problem is statistical difference, Sahai and Vadhan's complete problem for $\mathsf{SZK}$ \cite{SV}; at the other end it is $\PS$-complete (Theorem~\ref{thm:hard}). For programs with $m$-bit outputs, any fixed set $C$ of $k$ cuts and $\delta\ge1/\mathrm{poly}(N)$, distinguishing $d_C\le\delta^2/(512S_k)$ from $d_C\ge\delta$ is in $\mathsf{SZK}$, and it is $\mathsf{SZK}$-complete when also $\delta\le1-1/\mathrm{poly}(N)$ \cite[Thms.~3.2, 3.3]{KCUT}. Here $S_k=s_1\cdots s_k$ ($S_0=1$) is the number of leaves of the branching-tree sampler that draws $s_j$ continuations at the $j$-th cut, with $s_j$ fixed in \cite[Thm.~3.2]{KCUT}, and $S_k=O_k\bigl(((N+\log(2/\delta))/\delta^2)^k\bigr)$. The sampler gives membership, and statistical difference embeds directly. The exact-zero version, $d_C=0$ against $d_C\ge\delta$ with $1/\mathrm{poly}(N)\le\delta\le1-2^{-\sqrt N}$, is in $\mathsf{SZK}$ and is hard for public-coin honest-verifier perfect zero knowledge with perfect completeness; at $k=0$ this hardness is due to Sahai and Vadhan~\cite{SV}. Black-box reductions from statistical difference to the exact-zero problem are limited. If a deterministic or perfectly complete randomized reduction makes $q_{\mathrm{red}}$ oracle queries and its output circuits make $q_{\mathrm{eval}}$ queries per evaluation, then it cannot map statistical difference with thresholds $2^{-n}$ and $1-2^{-n}$, on samplers with $r\ge n+\log_2(q_{\mathrm{red}}+S_kq_{\mathrm{eval}})$ random bits, to the exact-zero problem. Some condition of this kind on $r$ is needed: at $r=n$ and $k=0$ there is such a reduction with three queries per evaluation \cite[Thms.~3.4, 3.5]{KCUT}. Two-sided constant gaps take one cut out of $\mathsf{SZK}$ unless the polynomial hierarchy collapses: distinguishing $d_C\le\frac13$ from $d_C\ge\frac23$ at one cut (and likewise $\gamma$ from $1-\gamma$ for every constant $\gamma<\frac12$) is $\NP$-hard at logarithmic output length and $\mathsf{AM}$-hard at polynomial output length, and it is not in $\mathsf{coAM}$ unless the polynomial hierarchy collapses \cite[Thm.~4.5]{KCUT}. Every cut set can be approximated in polynomial space \cite[Thm.~6.2]{KCUT}. For Boolean outputs and zero cuts the output law is a single bias, which sampling estimates to constant accuracy; two cuts are $\mathsf{SZK}$-complete with the same small-yes promise $d_C\le\delta^2/(512S_2)$ against $d_C\ge\delta$, and three cuts are $\mathsf{AM}$-hard at inverse-polynomial gaps \cite[Thm.~7.4]{KCUT}. In the query model a fixed number of cuts costs $O_{k,m,\eps}(1)$ queries for $m=O(1)$; for Boolean outputs this number is a tower of height $k-1$ in $\Omega(1/\eps)$, and the height is tight; with $\log^*N+O(1)$ cuts, $\Omega(2^{N/8})$ queries are needed at a constant gap \cite[Thms.~5.2, 7.6, Cor.~7.7]{KCUT}. So the number of cuts is a resource that moves the problem from $\mathsf{SZK}$ to $\PS$, and the position of the threshold is open (Problem~\ref{pr:szk}).

\subsection{The counting hierarchy and verification of privacy}

With one cut, the Boolean distance is a one-dimensional transport problem between the laws of the conditional biases after the cut, that is, the integral of the absolute difference of two distribution functions. Exact $k$-cut distance satisfies an identity with stochastic satisfiability of $k$ alternations, which makes it $\PP^{\NP}$-hard at $k=1$ and $\Pi_{2k}\mathsf P$-hard in general \cite[Thm.~7.8, Cor.~7.9]{KCUT}. For one cut and a rational threshold the exact problem is $\PP^{\PP^{\PP}}$-complete \cite[Thm.~6]{PRIV}, with membership from \cite[Prop.~7.10]{KCUT}.

The same comparison of laws of conditional quantities is what one does when one verifies differential privacy. A mechanism is a Boolean circuit $M(x,r)\in\F_2^\ell$ with data $x\in\F_2^{d}$ and uniform coins $r$; write $P_x$ for its output law. For rationals $\alpha=e^\eps\ge1$ and $\delta\in[0,1]$, given in binary, the decision task is whether every ordered pair $x,x'$ at Hamming distance one satisfies
\[
 H_\alpha(P_x,P_{x'})=\sum_y\bigl(P_x(y)-\alpha P_{x'}(y)\bigr)_+\le\delta .
\]
This is $(\eps,\delta)$-differential privacy of loop-free programs in the model of Gaboardi, Nissim and Purser~\cite{GNP}, who placed it in $\mathsf{coNP}^{\PP^{\PP}}$ and proved a lower bound. Affine mechanisms can be verified in polynomial time at every output length. Quadratic mechanisms can be verified in time $2^{O(2^\ell)}\mathrm{poly}(N)$, so in polynomial time up to $\ell=\log\log N+O(1)$; at $\ell=O(\log N)$ the problem is $\mathsf{coNP}$-complete, and under the exponential time hypothesis the dependence on $\ell$ cannot be improved to $2^{o(2^\ell)}$ \cite[Thm.~1]{PRIV}. At unrestricted output length verifying $(\eps,\delta)$-privacy is $\mathsf{coNP}^{\PP^{\PP}}$-complete, which matches the upper bound of Gaboardi, Nissim and Purser \cite{GNP}, already at the fixed parameters $(0,\frac18)$ and $(\ln2,\frac1{32})$, for $\mathsf{AC}^0$ mechanisms and for mechanisms in which every output bit reads four bits \cite[Thm.~2]{PRIV}. The fixed parameters come from one step of the reduction: deciding whether a sampling circuit is at total variation greater than $\frac18$ from uniform is $\PP^{\PP}$-complete, with an explicit inverse-exponential margin, by the counting identity $|H-1|+|B-H|=B-1+2\cdot\mathbf 1\{H=0\}$ for an integer $H\in[0,B]$. A diagonal construction on two copies of the witness then adds the $\mathsf{coNP}$ quantifier, and a four-outcome gadget with $H_2(\widetilde P,\widetilde U)=\frac14\TV(P,U)$ moves the threshold from $(0,\frac18)$ to $(\ln2,\frac1{32})$. The full proof is in the manuscript~\cite{PRIV}, which is not yet public. Locality two is easy: a $2$-local mechanism either has identical output laws on neighbouring data or has a pair with $H_\alpha\ge\frac14+\frac14(2-\alpha)_+$, the bound is sharp, and the two cases are separated in linear time \cite[Thm.~3]{PRIV}. Perfect privacy of quadratic mechanisms takes time $2^\ell\mathrm{poly}(N)$ and is $\mathsf{coNP}$-complete with one data bit and $3$-local outputs \cite[Thm.~4]{PRIV}. So perfect privacy has an unconditional locality threshold between two and three.

A quantified relative of these counting problems is the number of winning Skolem strategies of a quantified Boolean formula whose matrix is one polynomial equation over $\F_2$, homogeneous and linear in the existential bits. The winning strategies then form a vector space; homogeneity matters, since over $\F_2$ the equation $y+1=0$ has winning set $\{1\}$, which is not a vector space. The quantity computed is the dimension, the base-two logarithm of the number of winning strategies. It is computable in polynomial time at degree two, for any number of alternations; at degree three it realizes every nonnegative integer function with polynomially many output bits that is computable in polynomial space, under polynomial-time reductions that preserve the value, and with a bounded number of quantifier blocks the cubic problem is $\sharpP$-complete for one existential block and $\#\cdot\mathsf{coNP}$-complete for every fixed bound of at least two \cite{QBF}. The degree-three construction is the affine protocol of~\cite{CORE}.

\subsection{Circuit classes}

Monotonicity removes the time constraint. For monotone real-valued $F,G$ the optimal coupling is the identity, $d_1(F,G)=\E|F-G|$, and for unate Boolean functions the optimal coupling is a fixed flip of the input \cite[Thm.~3.1]{CIRC}. Consequently, for monotone circuits and linear threshold functions the distance has an additive approximation in $\BPP$, its exact value is $\sharpP$-complete, and its zero test ranges from polynomial time (monotone DNF against DNF) through dualization to $\mathsf{coNP}$-complete (monotone depth three, threshold functions) \cite[Thm.~3.3]{CIRC}. For DNFs of width $w$ a quantitative form of the known junta theorems for DNFs gives a linear-time approximation at every fixed accuracy \cite[Thm.~4.1]{CIRC}. Width four is already enough for $\PS$-completeness of the exact zero test, with every variable in at most eleven terms \cite[Thm.~4.2]{CIRC}, and for polynomial-size DNFs the gaps $0$ against $1/N$ and $\frac14$ against $\frac14+\delta$ are $\PS$-complete \cite[Thm.~4.3]{CIRC}. Zero-error encodings by additive shares, the device behind Theorem~\ref{thm:vc}, exist for a predicate exactly when it is affine \cite[Thm.~5.1]{CIRC}. In threshold circuits depth one is easy and depth two is $\PS$-complete for the zero test and at gap $\frac14$; the gap $0$ against $\gamma$ is $\PS$-complete in depth-three $\mathsf{TC}^0$ and depth-two $\mathsf{AC}^0[\oplus]$, and $0$ against $\frac12-\frac\lambda N$ at constant depth \cite[Thm.~5.3]{CIRC}.

\subsection{Boolean function analysis}

The automorphism group $\mathrm{Aut}(T_N)$ plays the role that the hyperoctahedral group plays in classical Boolean analysis. Define the causal influence of time $i$ as $\mathrm{Inf}^{\mathrm c}_i(F)=\E_u\,d(F_{u0},F_{u1})$ over prefixes $u$ of length $i-1$. It is invariant under recoding, lies between the martingale energy and the classical influence, $v_i(F)\le\mathrm{Inf}^{\mathrm c}_i(F)\le\mathrm{Inf}_i(F)$, with equality on the right for unate functions, and equals twice the distance from $F$ to the functions that ignore time $i$ \cite[Thm.~3.2]{OBA}. A causal log-Sobolev inequality holds with the classical constant $2$, and a causal KKL theorem follows: some time has causal influence at least $(\frac12-o(1))V\ln(N/V)/N$, where $V$ is the variance, tight on tribes \cite[Thms.~4.2, 4.4]{OBA}. Causal decision-tree depth can collapse under recoding: inner product on $2m$ bits has causal depth $m+1$ \cite[Thm.~6.2]{OBA}.

The energy $v_i$ is also an ordered Fourier quantity. If $T$ is drawn with probability $\widehat f(T)^2$ for $f=(-1)^F$, then $v_i(F)=\Pr[\max T=i]$. Call $L_d(\eps)$ the least number of times that capture all but $\eps$ of the energy of every polynomial of degree $d$ over $\F_2$, in every order. Then $L_3(\eps)\le(20+o(1))\log_2^2(1/\eps)$, which is the right order, $L_4(\eps)=O(\log^4(1/\eps))$, and $L_d(\eps)=O_d(\log^{a_d}(1/\eps))$ with $a_d=(2d-3)(d-3)!-1$ for every fixed $d\ge3$, against the lower bound $L_d(\eps)\ge(1-o(1))\log_2^{d-1}(1/\eps)/(d-1)!$ \cite{OFL}; the bounds for $d\ge4$ use a quantitative bias--rank theorem. The cubic bound implies the structural theorem of Chattopadhyay, Hatami, Hosseini, Lovett and Zuckerman for single cubics \cite{CHHLZ}, in the stronger ordered form. Energy localization is weaker than causal junta approximation: by Theorem~\ref{thm:cubic}(d) the number of times needed for the latter is not bounded by any tower of fixed height.

\subsection{Hardness amplification}

Causal distance tensorizes exactly: $1-d(\bigotimes_jF_j,\bigotimes_jG_j)=\prod_j(1-d(F_j,G_j))$, and the same holds for cut distances with cuts between blocks, while agreement under total variation can be strictly super-multiplicative and the one-sided distance fails to tensorize \cite[Thms.~3.1, 3.3]{AMP}. Sequential XOR obeys an exact $2\times2$ matrix product, and it cannot amplify when one of the two programs is balanced: then $d(F^{\oplus k},G^{\oplus k})\le\frac{2d_0}{1+2d_0}$ for all $k$, where $d_0=d(F,G)$ \cite[Thm.~4.1, Cor.~4.2]{AMP}. Monotone combiners behave the opposite way: for every unate $\Phi$ and balanced pairs, the distance of the combined programs equals the noise sensitivity of $\Phi$ at the vector of distances, so recursive majority amplifies every balanced pair to $\frac12-\eps$, and every monotone combiner needs $\Omega(d_0^{-2})$ copies \cite[Thms.~4.4, 4.5]{AMP}. The chirality $\chi(H)=d(H,1-H)$ is multiplicative under XOR; for balanced functions it vanishes for $N\le3$, its maximum is $\frac14$ at $N=4$ and $\frac38$ at $N=5$, and deciding $\chi=0$ against $\chi\ge\gamma$ is $\PS$-complete for every fixed $\gamma<\frac12$ \cite[Sec.~5]{AMP}. A single coupling does not give a hardcore measure, but hardness against majorities of recoded programs does, by the minimax argument \cite[Thms.~6.1, 6.3]{AMP}.

\subsection{Meta-complexity and compression}

The canonical form of Section~\ref{sec:defs}, run on a layered branching program, minimizes it exactly under recoding in time linear in the sum of the widths \cite[Thm.~3.1]{META}. Compression at a single cut with $w$ centres is $\NP$-hard and $\mathsf{APX}$-hard, through an isometric embedding of the Hamming cube into the space of types \cite[Thms.~3.4, 3.5]{META}. Counting types gives a causal Shannon--Lupanov theorem: the worst-case causal circuit size is $(c\pm o(1))2^N/N$ and the typical size $(h\pm\eta)2^N/N$, with $c=0.42843\ldots$ and $h=0.37528\ldots$; along the way, every orbit has at most $2^{\frac34 2^N-1}$ elements, and this is tight \cite[Thms.~4.1, 4.5]{META}. These are the constants of Theorem~\ref{thm:index}: the memory of random access under recoding and the circuit size of a random function under recoding are governed by the same count. The causal minimum circuit size problem is in $\NP$, natural properties and pseudorandom-function breakers follow below $(h-H_2(\eps))2^N/N$, and causal Kolmogorov complexity is the Kolmogorov complexity of the canonical form up to an additive constant \cite[Thms.~4.6, 5.1]{META}.

\subsection{Streaming and communication}

Two one-pass programs that read in time order have an exact optimal coupling computable in space $\lceil\log_2(W_FW_G)\rceil$, and a two-block version of random access shows that both memories are needed \cite[Thm.~3.1]{STREAM}. Small programs do not make small couplings: for inner product against an addressed bit, a coupler with advantage $\gamma$ needs $m-2\log_2(3/\gamma)$ bits \cite[Thm.~3.2]{STREAM}. Limiting the state that a coupling may carry across a cut to $c$ bits turns the distance into $c$-bit one-way distributional communication complexity; for inner product the curve is determined up to a factor $2$ by Lindsey's lemma and a bent-function protocol \cite[Sec.~4]{STREAM}. Couplings that may revisit the prefix $p$ times are $(2p-1)$-round protocols, which gives a pass hierarchy from pointer chasing \cite[Sec.~5]{STREAM}. With an $s$-qubit register across the cut the distance becomes one-way quantum communication, and Boolean hidden matching gives an exponential separation: $O(\log n\log(1/\eps))$ qubits reach disagreement $\eps$, while classical couplings with constant advantage need $\Omega(\sqrt n)$ bits \cite{QCD}.

\subsection{Property testing}

Testing a property of $F$ up to recoding is testing under the group $\mathrm{Aut}(T_N)$, which has $2^{2^N-1}$ elements. The rank hierarchy controls queries exactly: if $R_r(F)=R_r(G)$, every algorithm with fewer than $2^{r+1}$ queries has advantage zero in distinguishing $F\circ\sigma$ from $G\circ\sigma$ for a random automorphism $\sigma$ \cite[Thm.~3.1]{CPT}. With the pairs of Theorems~\ref{thm:K} and~\ref{thm:tower}, there is an explicit known function for which testing distance $0$ against $\frac38$ needs $2^{\Omega(\sqrt{N/\log N})}$ queries, against $\tilde O(N)$ under the symmetric group \cite[Cor.~3.2]{CPT}. Known $k$-juntas have a one-sided non-adaptive tester with $O(4^k/\eps)$ queries; causal $1$-juntas need $\Theta(\log N+1/\eps)$ adaptive queries and $\Theta(N)$ non-adaptive ones at constant $\eps$; causal $k$-juntas are testable with $O(k^48^k\eps^{-2}\log N\log(k\log N))$ adaptive queries, and $\Omega(2^{k/2})$ are needed \cite[Thms.~4.3, 6.3, 6.5, Sec.~5]{CPT}.

Three later manuscripts add to this picture. Near the maximal distance, testing against a single-jump reference has a sharp threshold at $\frac12-\frac1{2N}$ (Section~\ref{sec:map}, \cite{TOS}). Halfspace references have a tolerant tester: for every fixed $0<\delta<\frac12$ there is $\eta(\delta)>0$, independent of $N$, such that $O_\delta(N)$ non-adaptive queries distinguish distance at most $\eta$ from distance at least $\delta$. One-sided error is much more expensive: for an explicit majority reference one-sided testing needs $\Omega(2^{N/2})$ queries, and for references given by chronological OBDDs the one-sided query complexity is independent of $N$ at width two and $2^{\Omega(N/\log N)}$ at width three, for infinitely many $N$ \cite[Thms.~1--3]{TOT}. Choosing the queries also matters: there is a balanced reference for which testing $d=0$ against $d\ge\frac1{50}$ needs $\Omega(2^N/N)$ uniformly random labelled examples, while $O(N^2)$ chosen queries suffice \cite[Thm.~1]{PAS}.

\subsection{Collective coin flipping}

In the perfect-information model of Ben-Or and Linial \cite{BOL}, a coalition controls a set of times and sets those bits as functions of the past. The answer to Problem~\ref{pr:coalition} is in~\cite{CC}: no fixed rank determines the value, prescribed coalitions are polynomial for quadratics and $\PS$-complete for balanced cubics at every constant gap, and for a balanced polynomial of degree $d$, every target bit fixed in advance and every $1\le t\le d$, some set of at most $t$ positions, chosen for that target before play, forces the target with probability at least $\frac12+2^{t-d-1}$; the bound is sharp for each target (outside $1\le t\le d$ it would exceed one).

\subsection{Cryptography}

Game-playing proofs compare interactive systems by identical-until-bad transitions, which are causal couplings of their randomness. The results below concern couplings that match, step by step, the specified conditional response laws of the two systems; other proof styles are not covered. For $q$-query systems the greedy stepwise maximal coupling is optimal among these against every adaptive distinguisher at once, and the bad-event probability $d_{\mathrm{game}}$ satisfies $\delta\le d_{\mathrm{game}}\le\min\{2q\delta,\ 15\sqrt q\,\delta(2+\log_2(1/\delta)),\ \sqrt{2q\delta}\}$, where $\delta$ is the adaptive advantage; so game hopping with such couplings loses at most about $\frac12\log_2q$ bits of security, and examples show that this is the right order \cite[Thm.~2.1]{CRYPTO}. A monotone dominance criterion characterizes lossless game hopping, which explains why the PRP/PRF switching lemma is lossless; on the one-bit truncated random permutation of $2K$ points the advantage is at most $q/K$, while every identical-until-bad coupling has bad-event probability $\Theta(\min\{1,q^{3/2}/K\})$ \cite[Thms.~3.1, 3.3]{CRYPTO}. Sequential indifferentiability is sandwiched by the one-sided distance and has the same zero set, and deciding it at gap $\frac1{24}$ is $\PS$-complete \cite[Thms.~4.2, 4.4]{CRYPTO}. From any one-way permutation there are polynomial-size programs at distance zero for which every polynomial-time causal coupling disagrees with probability $1-\mathrm{negl}(n)$ \cite[Thm.~5.1]{CRYPTO}.

\subsection{Entangled and quantum couplings}

For one tape, quantum strategies collapse to classical couplings, and even the synchronous isomorphism game governed by the quantum automorphism group of the tree, which is non-commutative for $N\ge2$, has exact quantum and non-signalling isomorphism equal to $d=0$, unlike quantum isomorphism of graphs \cite[Prop.~2.1, Thm.~2.4]{QCD}. For two parties on separate tapes, couplings that are local, entangled, commuting-operator or non-signalling give four distances, and they separate on small balanced pairs: a CHSH pair of quadratics on $4$ bits has $d_{\mathrm{ns}}=0<d^*=d_{\mathrm{qc}}=\frac{2-\sqrt2}4<d_{\mathrm{loc}}=\frac14$, and a Magic Square pair on $9$ bits has $d^*=0<d_{\mathrm{loc}}=\frac1{16}$ \cite[Thm.~3.5]{QCD}. On explicit truth tables $d_{\mathrm{ns}}$ is in $\Ptime$ and $d_{\mathrm{loc}}$ is $\NP$-complete, and through $\mathsf{MIP}^*=\mathsf{RE}$ \cite{JNVWY} the entangled distance is undecidable \cite{QCD}; the undecidability results rely on the cited reductions without rederiving them.

\subsection{Relational program logics}

The one-sided distance $d_\to(F,G)$ lets the second tape be produced by any non-anticipating simulator that keeps it uniform; it is the dyadic case of Lassalle's causal transport and the semantics of simulation in probabilistic relational Hoare logic. It is a quasimetric between total variation and $d$, and its mutual zero set is exactly $d=0$, so it orders the types \cite[Thm.~2.3]{PRHL}. It is not Lipschitz equivalent to $d$: balanced threshold-circuit pairs have $d=\frac12$, $d_\to(F,G)=0$ and $d_\to(G,F)=O(1/N)$ \cite[Thm.~3.3]{PRHL}. There is no local dynamic program, but clamped dual potentials and a nested Frank--Wolfe method approximate $d_\to$ in polynomial space, and a reversal version of the address lemma makes it $\PS$-complete at every fixed gap below $\frac18$ \cite[Thms.~4.4, 5.4]{PRHL}. Up-to-bad lockstep pRHL proves exactly the bounds $d\le\delta$, and its non-anticipating relaxation exactly $d_\to\le\delta$ \cite[Sec.~6]{PRHL}.

\subsection{Markov chains}

Markovian couplings are the standard tool for mixing times. That they can be exponentially slower than mixing is known: Anil Kumar and Ramesh proved it for the Jerrum--Sinclair chain on matchings~\cite{KR}. The new claim concerns a specific chain. For the bases-exchange walk on the bases of $\F_2^r$, which mixes in $O(r\log r)$ steps, every Markovian coupling needs time exponential in $r$ from some starting pairs, and the same holds for the bases of the projective geometry over every finite field; a simple coupling meets in time $2^{O(r)}$ from every pair, so the optimal worst-case Markovian coupling time is $2^{\Theta(r)}$ \cite[Thms.~1.1, 1.2, Prop.~5.8]{MC}. These lower bounds are new and have not yet been verified independently. The walk on $GL_n(\F_q)$ that resamples a random row mixes in $\Theta(n\log n)$ steps for $q\le\exp(n^{O(1)})$, by entropy contraction, yet path coupling in the word metric of row additions expands \cite[Thm.~7.3, Prop.~7.6]{MC}. For chains given by circuits that mix in polynomial time, it is $\PS$-complete to distinguish chains with a polynomial-time Markovian coupling from chains on which every Markovian coupling needs exponential time, even when every step changes at most two bits of the state \cite[Thm.~8.4, Cor.~8.14]{MC}.

\subsection{Robust option pricing}

For binomial price laws, a joint law that keeps both prices martingales in the joint filtration is the same thing as a bicausal coupling. For two assets with known binomial martingale laws given by transition circuits, it is $\PS$-complete to distinguish a lower price of the exchange option at most $T^{-2}$ from one at least $\frac12-\frac6T$, even when the two assets have the same joint law on every set of at most $T/8$ dates \cite[Thm.~1.1]{EX}. For joint models chosen by circuits of a given size the lower price is $\MA$-complete to approximate, so unless $\PS=\MA$ some markets have lower price at most $T^{-2}$ while every joint model computed by a polynomial-size circuit prices the option near $\frac12$ \cite[Thm.~6.2]{EX}.

\subsection{Constraint satisfaction with staged revelation}

A graph and an order of its vertices are known in advance. A \emph{fair} vertex receives a uniform colour in $\{0,1\}$ when it arrives, and a \emph{controlled} vertex is coloured irrevocably by a policy that sees only the past. Let $\mathrm{OPT}$ be the largest expected number of cut edges. This is a causal distance. For a graph with $m$ edges, with any arrival order and any set of fair vertices, there are two balanced decision trees $L_G,R_G$ of depth at most $\log_2M+3$ with
\[
 d(L_G,R_G)=\frac{m-\mathrm{OPT}}{2M},
\]
where $M$ is the power of two with $m\le M<2m$ \cite[Prop.~17]{STAGED}; the proof is the address lemma with an edge and the parity of its endpoint colours as the label. The feasible matrices of the natural semidefinite relaxation are exactly the covariance matrices of Gaussian vectors whose history at every time is independent of the fair coordinates still to come, a Gaussian form of the causality constraint, and the rounding of Goemans and Williamson~\cite{GW} can be carried out in time order \cite[Thm.~1, Prop.~18]{STAGED}. So under any interleaving of fair and controlled vertices $\mathrm{OPT}$ is approximated within $\alpha_{\mathrm{GW}}-\eps$, with $\alpha_{\mathrm{GW}}=0.8785\ldots$, in randomized polynomial time, and the distance lies in the interval
\[
 \frac{m-\mathrm{SDP}(G)}{2M}\ \le\ d(L_G,R_G)\ \le\ \frac{m-\alpha_{\mathrm{GW}}\,\mathrm{SDP}(G)}{2M},
\]
which can be computed to any accuracy in polynomial time \cite[Cor.~19]{STAGED}. In the other direction, for an absolute $\gamma>0$ it is $\PS$-complete to distinguish $\mathrm{OPT}/m=\frac34$ from $\mathrm{OPT}/m\le\frac34-\gamma$ on subcubic graphs whose fair vertices are leaves, so a fixed gap of the distance at an interior value is $\PS$-complete for these trees \cite[Thm.~3, Cor.~20]{STAGED}; the gap $0$ against a constant remains Problem~\ref{pr:dt}. For bipartite graphs the exact value is $\sharpP$-complete under Turing reductions already when all fair vertices arrive first, while under any interleaving the normalized value $\mathrm{OPT}/m$ has an additive $\eps$-approximation in time $2^{O(1/\eps^2)}$ times a polynomial \cite[Thms.~4, 6]{STAGED}. The rounding extends to every fixed finite payoff language that is closed under independent transitive relabelings, where the approximation curve of the offline basic semidefinite program is attained up to any constant slack \cite[Thm.~2]{STAGED}.

\begin{table}[tp]
\centering\small
\begin{tabular}{>{\raggedright}p{0.2\textwidth}>{\raggedright}p{0.6\textwidth}p{0.1\textwidth}}
\toprule
Area & Representative result & Source\\
\midrule
$\mathsf{SZK}$ & fixed $k$ cuts, $d_C\le\delta^2/(512S_k)$ vs.\ $d_C\ge\delta$: $\mathsf{SZK}$-complete; one cut, $\frac13$ vs.\ $\frac23$: $\mathsf{AM}$-hard & \cite{KCUT}\\
Counting & exact one-cut distance $\PP^{\PP^{\PP}}$-complete & \cite{PRIV}\\
Privacy & $\mathsf{coNP}^{\PP^{\PP}}$-complete at fixed parameters; locality $2$ against $3$ & \cite{PRIV}\\
Circuit classes & monotone rigidity; width-$4$ DNF zero test $\PS$-complete & \cite{CIRC}\\
Boolean analysis & causal KKL; energy of cubics on $O(\log^2(1/\eps))$ times & \cite{OBA,OFL}\\
Amplification & exact tensorization; XOR fails, majority succeeds & \cite{AMP}\\
Meta-complexity & causal Shannon--Lupanov constants $c$ and $h$ & \cite{META}\\
Streaming & coupling memory $=$ one-way communication; pass hierarchy & \cite{STREAM}\\
Testing & rank--query duality; $2^{\Omega(\sqrt{N/\log N})}$ for a known function; sharp threshold at $\frac12-\frac1{2N}$ for single-jump references & \cite{CPT,TOS}\\
Coin flipping & quadratic coalitions in $\Ptime$, cubic $\PS$-complete & \cite{CC}\\
Cryptography & stepwise identical-until-bad couplings lose at most about $\frac12\log_2q$ bits & \cite{CRYPTO}\\
Quantum & CHSH and Magic Square separations; entangled distance undecidable & \cite{QCD}\\
Program logics & one-sided distance: antisymmetric, $\PS$-complete & \cite{PRHL}\\
Markov chains & bases-exchange walk: Markovian couplings exponentially slow (unverified); $\PS$-complete & \cite{MC}\\
Finance & robust exchange-option bounds $\PS$-complete; $\MA$ for small models & \cite{EX}\\
Staged revelation & expected Max-Cut is an affine function of $d$; ratio $\alpha_{\mathrm{GW}}$ under any interleaving; a fixed gap is $\PS$-complete & \cite{STAGED}\\
\bottomrule
\end{tabular}
\caption{The framework outside the complexity map of Section~\ref{sec:map}.}\label{tab:survey}
\end{table}

\section{The common tools}\label{sec:tools}

The results of Sections~\ref{sec:map} and~\ref{sec:survey} use few tools. We list them here, with Table~\ref{tab:tools} as a summary, since they are what a reader can try on a new problem.

\paragraph{1. A coupling is an online strategy.} The flip $e_i$ is chosen from the past, exactly as a prover's message, a coalition's move, a simulator's answer or a game hop is. This is why interactive proofs compile into distances (Theorem~\ref{thm:vc}), why couplings computed by small circuits give $\MA$ and $\NP^{\PP}$ (Theorem~\ref{thm:sizecoupling}), why game hopping, coalitions and indifferentiability fit the framework, and why two-party versions meet nonlocal games and $\mathsf{MIP}^*$. Total variation does not restrict the coupling in time, so none of these settings fits it.

\paragraph{2. The address lemma transfers gaps exactly.} Lemma~\ref{lem:address} turns the probability that two coloured prefixes can be matched into a distance with no loss, and the product form of Proposition~\ref{prop:D} iterates it. The same identity drives the gap amplification to $\frac12-\frac\lambda N$ and the query lower bounds, and it has a reversal version for the one-sided distance and a bipartite version for entangled couplings.

\paragraph{3. Martingale energy is ordered Fourier mass.} Under every causal coupling, increments of the two conditional means at different times are orthogonal, and the same-time products determine the correlation $\E[(-1)^{F(X)+G(Y)}]$. This gives Theorem~\ref{thm:energy} and Proposition~\ref{prop:onestep}. The energy $v_i$ is the Fourier mass whose last element is $i$, so the analysis of Boolean functions enters through it: causal influence and KKL, localization of low-degree polynomials and the value of a coalition of one position all run through the same martingale.

\paragraph{4. Types have canonical forms.} The type of $F$ has a canonical form computed by sorting children, and residual types at a cut are the states of the best program after recoding. Exact memory (Proposition~\ref{prop:cutwidth}), minimization of branching programs, the counting of orbits behind the constants $c$ and $h$ and the coupler for one-pass programs are applications of this one fact, and the ranks, which are coarser invariants of the type, control queries in property testing.

\paragraph{5. Cuts reduce the distance to transport between counts.} With one cut the distance compares multisets of subtree weights, and with $k$ cuts it nests $k$ such comparisons. This is where the counting hierarchy enters (Proposition~\ref{prop:kcut-Ek}, Theorem~\ref{thm:onecut}), and the same structure, transport between laws of conditional quantities, is what verification of differential privacy has to decide.

\paragraph{6. Additive shares and the degree threshold.} The compiler of Theorem~\ref{thm:vc} works because each program can compute its own share of every affine check, and zero-error additive shares exist exactly for affine predicates \cite{CIRC}. Quadratic programs have a rigid causal normal form (Section~\ref{sec:lowdeg}), while degree three leaves room to carry a verifier's affine checks. Roughly this is why degree two is easy and degree three hard in four problems: the distance itself (for quadratics the zero test is in $\Ptime$ and the value has a deterministic relative approximation scheme; for cubics the zero test is $\PS$-complete), exact memory (quadratic widths in $\Ptime$, cubic widths $\sharpP$-hard), prescribed coalitions (quadratics in $\Ptime$, cubics $\PS$-complete) and Skolem strategy counting (degree two in $\Ptime$, degree three realizing all of polynomial space). Privacy verification at logarithmic output length has the split one degree lower (affine in $\Ptime$, quadratic $\mathsf{coNP}$-complete), and perfect privacy a split between locality two and three.

\begin{table}[tp]
\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}}
\toprule
Tool & Mechanism & Where it is used\\
\midrule
1. Couplings as online strategies & Flips $e_i(X_{<i})$ act as prover/simulator moves & Value compiler ($\PS$), size-bounded couplings ($\MA$, $\NP^{\PP}$), game-hopping loss, coalitions, nonlocal games ($\mathsf{MIP}^*$)\\
2. Address lemma \& exact tensorization & Converts prefix-matching advantage to Boolean distance without loss; multiplies over blocks & $\frac12-\frac\lambda N$ hardness ($\mathsf{AC}^0[2]$, $\mathsf{TC}^0$), $2^{\Omega(N/\log N)}$ query lower bounds, XOR--majority amplification dichotomy, one-sided and bipartite reductions\\
3. Ordered martingale / Fourier energy & Increments at different times orthogonal, same-time products give the correlation; $v_i(F)=\Pr[\max T=i]$ & $\BPP$ test at $\frac12-\frac{1}{256N}$, complement revelation, causal log-Sobolev and KKL, ordered Fourier localization for degree-$d$ polynomials\\
4. Residual-type canonization & Sorting subtrees yields minimal state spaces and rank invariants & Chronological OBDD exact algorithm, $\mathrm{INDEX}_m$ memory, causal Shannon--Lupanov ($c,h$), ROBP minimization, rank--query duality in testing\\
5. Nested $k$-cut transport & Replaces full tree isomorphism with $k$-level multiset transport & cut hierarchy from $\mathsf{SZK}$ to $\PS$, exact one-cut value $\PP^{\PP^{\PP}}$-complete, $\tilde\Theta(2^{n/2})$ threshold degree of one-cut equivalence\\
6. Additive shares and degree & Zero-error additive shares exist iff the predicate is affine; normal form at degree $2$, room for encodings at degree $3$ & Degree $2$: zero test in $\Ptime$ and relative approximation of $d$; degree $3$: $\PS$- or $\sharpP$-hard for $d$, memory, coalitions and Skolem counting\\
\bottomrule
\end{tabular}
\caption{The six tools and where they are used.}\label{tab:tools}
\end{table}

\medskip
Two features recur. Hardness comes from reading the randomness out of time order: the exact distance is polynomial for programs that read in time order (Theorem~\ref{thm:obdd}), and leaving that order by $O(\log N)$ bits gives $\PS$-completeness (Theorem~\ref{thm:order}). And for circuits, for queries and for threshold circuits of constant depth the hardness reaches the scale $\frac12-\Theta(1/N)$, where the energy test of Section~\ref{sec:energy} takes over.

\section{Related work}\label{sec:related}

\paragraph{Filtrations and adapted transport.} Section~\ref{sec:origins} describes the sources of the distance. Beyond those, the adapted Wasserstein distance has been studied through higher rank signatures \cite{BLO} and computed on scenario trees \cite{EP,Moulos}. The general bound $N-1$ for the rank hierarchy and its sharpness are Theorems~4.11 and~7.1 of \cite{BBP}. Our contribution relative to this literature is the complexity theory and the computational interpretation; on the structural side, the exact threshold of Theorem~\ref{thm:K}, its uniqueness at even $N$, the cut threshold $N-2$ and the tower pairs.

\paragraph{Behavioural metrics.} Probabilistic bisimulation metrics \cite{DGJP,vBW} iterate Kantorovich liftings of one-step transitions. On the dyadic tree the fully iterated lifting is $d$ itself. The lifting has to be iterated $N$ times to reach the root. The rank hierarchy is a different refinement: it compares laws of whole paths of lower-rank values, and it separates all types after $\lfloor N/2\rfloor$ steps.

\paragraph{Trees and isomorphism.} Distance zero is isomorphism of labelled complete binary trees (Section~\ref{sec:origins}). Our hardness results concern descriptions that are not tree grammars, such as circuits and programs that read out of order. Testing isomorphism of Boolean functions under the full symmetric group is studied in property testing \cite{AB}, and testing equivalence under a general permutation group by Babai and Chakraborty~\cite{BC}, mainly for primitive groups; here the group is the automorphism group of the tree, which is imprimitive and which they name as a test case, and Section~\ref{sec:survey} describes what changes.

\paragraph{Transport and complexity.} Optimal transport between distributions given succinctly is hard in general; for instance, Ta\c{s}kesen, Shafieezadeh-Abadeh, Kuhn and Natarajan prove $\sharpP$-hardness for transport between a product of Bernoulli laws and a law with two atoms \cite{TSK}. Causal distance is a transport problem whose hardness comes from the time constraint itself: without it, the distance between Boolean outputs is a difference of two acceptance probabilities.

\paragraph{Interaction and stochastic games.} The reductions of Section~\ref{sec:interaction} use the hardness of approximating stochastic satisfiability \cite{CFLS}, Shamir's protocol \cite{Shamir,Shen} and the $\NP^{\PP}$-completeness of E-MAJSAT \cite{LGM}. Causal source codes \cite{NG} restrict the reproduction to depend on the past of the source; our memory results allow, in addition, a time-respecting recoding of the input before the program runs.

\section{Open problems}\label{sec:open}

We list the problems we consider most useful, roughly in order of how directly they test the framework.

\begin{problem}[The gap window]\label{pr:window}
For balanced circuits, find the infimum of the $\lambda$ for which distinguishing $d=0$ from $d\ge\frac12-\frac\lambda N$ is $\PS$-hard. By Proposition~\ref{prop:D} it is at most $\frac12$, and the problem is in $\BPP$ for $\lambda=\frac1{256}$. In the query model the scale is also $1/N$ (Theorem~\ref{thm:query-linear}): the number of queries is $2^{\Omega(N/\log N)}$ for $\lambda>\frac9{16}$ and polynomial for $\lambda=\frac1{256}$. Whether $\frac9{16}$ can be lowered to $\frac12$ for all $N$ was open. It can, and for single-jump references $\frac12$ is the exact threshold \cite{TOS} (Section~\ref{sec:map}). What remains in the query model is the threshold constant for unrestricted references, which lies between $\frac1{128}$ and $\frac12$.
\end{problem}

\begin{problem}[Multiset equality of $\GapP$ values]\label{pr:mse}
Let $f(p)=\#\{y:A(p,y)\}-\#\{y:B(p,y)\}$ and $g(p)$ likewise, for polynomial-time witness predicates $A,B$ given as circuits, with $p\in\{0,1\}^t$ and $y$ of polynomial length. Decide whether the multisets $\{\!\{f(p)\}\!\}$ and $\{\!\{g(p)\}\!\}$ coincide. Single-cut equivalence is the case of subtree weights. (If $f$ and $g$ are themselves computed by polynomial-time circuits with integer outputs, the identity in Theorem~\ref{thm:onecut}(a) already gives membership in $\CeqP$.) With $t$ and $N-t$ both linear, is the problem in $\CeqP$, or hard for a class above it? By Theorem~\ref{thm:onecut}(c), membership in $\CeqP$ would need a non-relativizing argument.
\end{problem}
\noindent\emph{Answer announced.} Kuosa~\cite[Thm.~1]{Kuosa} announces that single-cut equivalence of circuits is complete for $\CeqP^{\PP}=\CeqP^{\CeqP}$ under deterministic polynomial-time many-one reductions, even when both sides of the cut have the same length, and that the problem above has the same classification. It is then in $\CeqP$ if and only if the counting hierarchy collapses to $\CeqP$.

\begin{problem}[Reading order]\label{pr:order}
Close the gap between $\log\log N$ early future bits (quasi-polynomial) and $\log N$ ($\PS$-complete) in Theorem~\ref{thm:order}. For reverse time order the fixed-gap problem is $\PS$-complete at polynomial width and the exact distance is polynomial at width $O(\log N)$ (Theorem~\ref{thm:order}(e)); which widths in between are hard?
\end{problem}

\begin{problem}[Shallow trees at a fixed gap]\label{pr:dt}
Is distinguishing $d=0$ from $d\ge\gamma$ $\PS$-hard for balanced decision trees of logarithmic depth and a fixed $\gamma>0$? Reading one random entry of a transcript loses a factor proportional to the number of entries; a positive answer seems to need an encoding in which logarithmically many queries expose a constant fraction of disagreement even after the second tape changes its challenges.
\end{problem}

\begin{problem}[Accuracy and degree]\label{pr:degree}
For cubics, at which vanishing accuracy does approximation stop being polynomial, between $2^{-\log^*N}$ ($\PS$-hard) and fixed $\eps$ (polynomial)? For quartics, is every fixed gap in $\Ptime$? The structure theorem of Haramaty and Shpilka already covers biased quartics \cite{HS}; what is missing is the time-ordered part, a transport lemma for cubic tags with bounded query depth, the analogue of the quadratic-tag lemma behind Theorem~\ref{thm:cubic}(c).
\end{problem}

\begin{problem}[Levels of the rank hierarchy]\label{pr:levels}
Is rank-$k$ equality $\mathsf{E}_{k+1}$-complete (Proposition~\ref{prop:rankCH})? We expect the answer to be negative already for $k=1$, because the path of conditional means exposes the structure of each residual. The cut version may behave better.
\end{problem}
\noindent\emph{Answer announced.} The answer is announced to be positive, against our expectation: for every fixed $k\ge1$, equality of rank $k$ is $\mathsf{E}_{k+1}$-complete, even for balanced pairs that agree at rank $k-1$ and under every set of at most $k$ cuts \cite[Thm.~7]{Kuosa}.

\begin{conjecture}\label{conj:cuts}
For circuits and fixed $k\ge0$, equivalence under a given set of $k$ cuts is $\mathsf{E}_{k+1}$-complete under polynomial-time many-one reductions.
\end{conjecture}

The levels are those of Section~\ref{sec:structure}, defined by iterating $\CeqP$, not $\PP$, and the upper bound is Proposition~\ref{prop:kcut-Ek}. For $k=0$ the statement holds: equality of acceptance counts is $\CeqP$-complete. For $k=1$ it says that single-cut equivalence, the subtree-weight case of Problem~\ref{pr:mse}, is $\CeqP^{\CeqP}$-complete. An earlier version of this conjecture had $\mathsf{E}_k$; that is false at $k=0$ unless $\Ptime=\CeqP$, and at $k=1$ it predicted $\CeqP$-completeness, which by Theorem~\ref{thm:onecut}(c) would need a non-relativizing proof. We state the conjecture to make the target precise; nothing in this paper depends on it. Kuosa~\cite[Thm.~1, Sec.~7.2]{Kuosa} announces a proof of the conjecture for every fixed $k\ge1$.

\begin{problem}[Threshold classes at odd height]\label{pr:odd}
Describe the pairs of types of height $2r+1$ that agree up to rank $r-1$. At height $5$ there are $467$ such classes of size at least two.
\end{problem}
\noindent\emph{Progress announced.} For every $r\ge2$, Kuosa~\cite[Thms.~12, 13]{Kuosa} announces a complete invariant for rank $r-1$ at height $2r+1$: every class has at most five types, exactly two classes have five and exactly eight have four, and the largest distance inside a class is $\delta_{r-1}(2r+1)=5\cdot2^{-r-2}$.

\begin{problem}[Fixed ranks]\label{pr:rankgap}
For fixed $k\ge1$, is $\delta_k(N)=\frac12-\Theta(1/N)$? Theorem~\ref{thm:tower} leaves a logarithmic factor for $k\ge2$.
\end{problem}
\noindent\emph{Answer announced.} The answer is announced to be positive: $\delta_k(N)=\frac12-\frac{1+o(1)}{2N}$ for every fixed $k\ge1$, and more generally exactly when $k=o(N/\log N)$ \cite[Thms.~8, 15]{Kuosa}.

\begin{problem}[Coalitions]\label{pr:coalition}
Let a party control a set $S$ of time steps: at each $i\in S$ it sets the bit to any value, as a function of all earlier bits, while the other bits are fair. Characterize the largest $\Pr[F=1]$ it can force on a balanced $F$ in terms of the energy profile or the rank-$1$ invariant restricted to $S$. (Causal couplings cannot model this, since they preserve the uniform law of the tape.)
\end{problem}
\noindent\emph{Answer.} No fixed rank suffices \cite{CC}. The value is a function of the type, since a tree automorphism only exchanges children and maxima and averages are symmetric in them. But on $3r+1$ bits ordered as blocks $a,b,x,y$ of lengths $r,r,1,r$, the balanced quadratics $x+\sum_i a_iy_i$ and $x+\sum_i b_iy_i$ have the same conditional-mean path law, and the coalition controlling $a$ and $x$ forces the first with probability $1$ and the second with probability exactly $\frac12+2^{-r-1}$. For every rank, the pair $F_r,G_r$ of Theorem~\ref{thm:K} agrees through rank $r-1$, while the coalition of odd positions $\{1,3,\dots,2r-1\}$ forces $F_r$ surely and $G_r$ with probability $1-2^{-r}$. For one controlled position $i$ rank one does determine the value, which is $\E F+\E|M_i-M_{i-1}|$. For prescribed coalitions the optimal value is computable in polynomial time for quadratics and is $\PS$-complete to approximate within any constant gap for balanced cubics \cite{CC}.

\begin{problem}[Size of good couplings]\label{pr:circuits}
For which representations is $d_s(F,G)\le d(F,G)+\eps$ with $s$ polynomial in the description of $F$ and $G$? By Theorem~\ref{thm:sizecoupling} and the remark after it, a positive answer for decision trees of logarithmic depth at fixed $\eps$ would give $\PS=\MA$; for chronological OBDDs the dynamic program of Theorem~\ref{thm:obdd} yields small optimal couplings.
\end{problem}

\begin{problem}[Cuts between $\mathsf{SZK}$ and $\PS$]\label{pr:szk}
For multi-bit programs and a fixed number $k$ of cuts the gap problem with the promise $d_C\le\delta^2/(512S_k)$ against $d_C\ge\delta$ is $\mathsf{SZK}$-complete for $1/\mathrm{poly}(N)\le\delta\le1-1/\mathrm{poly}(N)$, and with all $N-1$ cuts it is $\PS$-complete \cite{KCUT}. How many cuts, as a function of $N$, are needed to leave $\mathsf{SZK}$, and how many to reach $\PS$? With two-sided constant gaps a single cut is $\mathsf{AM}$-hard and in $\PS$; where between them does it lie?
\end{problem}

\appendix
\section{Proofs of results not written up elsewhere}\label{app:proofs}

\begin{proposition}\label{prop:lift}
For $s,s'$ on $N$ bits and $k\ge0$: $\mathrm{Lift}(s)$ and $\mathrm{Lift}(s')$ have the same type if and only if $s$ and $s'$ do; $d(\mathrm{Lift}\,s,\mathrm{Lift}\,s')=\frac12d(s,s')$; and $R_{k+1}(\mathrm{Lift}\,s)=R_{k+1}(\mathrm{Lift}\,s')$ if and only if $R_k(s)=R_k(s')$.
\end{proposition}

\begin{proof}
Below depth $N$, $\mathrm{Lift}(s)$ has the subtree $F_1=x_{N+1}$ where $s=0$ and $G_1=x_{N+2}$ where $s=1$. These two height-$2$ types are distinct and both balanced, so a type isomorphism between lifts restricts to one between $s$ and $s'$, and conversely. For the distance, Lemma~\ref{lem:basic}(c) with leaf costs $d(F_1,F_1)=d(G_1,G_1)=0$ and $d(F_1,G_1)=\frac12$ at depth $N$ gives $\frac12d(s,s')$. For the ranks, every node of a lift at depth at most $N$ has mean $\frac12$, so rank $0$ carries only the height; along a path, the subtree at depth $N+1$ has mean in $\{0,1\}$ under $F_1$ and $\frac12$ under $G_1$. Hence the rank-$1$ value of a node at depth at most $N$ is a fixed function of the height and the fraction of $0$-leaves of $s$ below the corresponding node, which is rank $0$ of that node of $s$, and the same holds in reverse. Induction on $k$, using \eqref{eq:rankrec} on both sides, gives the statement for every $k$. We also checked it on all $231$ types at $N=4$ for $k\le3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:order}(a)]
Fix a time $i$ and a past $u\in\{0,1\}^i$. The OBDD reads its variables in an order $\pi$. Let $v$ be the node it reaches just before reading its first future bit. The residual $F_u$ is determined by $v$ together with the values of the pending past bits, which the program reads later; this gives at most $W2^{|D_i|}$ residuals. Alternatively, all early future bits are read before the last past bit, so $F_u$ is determined by the map that sends each assignment of the early future bits to the node reached after the last past bit; this gives at most $W^{2^{|E_i|}}$ residuals. For each time choose the smaller description. Run the recursion of Lemma~\ref{lem:basic}(c) depth first with memoization keyed by the pair of descriptions at each time, carrying one representative prefix for each key so that the children's descriptions can be computed by simulating the OBDDs. The number of keys per time is the product of the two bounds, and each description is computed in time polynomial in $N$, $W$ and $2^{|E_i|}$. With $|D_i|=O(\log N)$ or $|E_i|=O(1)$ at every time this is polynomial, and with $|E_i|\le\log\log N+O(1)$ it is $W^{O(\log N)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:order}(b)]
Take the hard instances of Theorem~\ref{thm:hard}(ii). There the tape consists of the protocol transcript, then a selector $j$ of $O(\log N)$ bits, then a suffix of fair bits, and each program reads $j$, a constant number of $O(\log n)$-bit field words of its own transcript that entry $j$ depends on, and the suffix bit addressed by $(j,\text{entry})$ \cite[Thm.~3.1]{CORE}. Let an OBDD read the selector first, then the transcript in time order, then the suffix in time order. After the selector it keeps $j$ and the constant number of relevant words, which is $J\cdot2^{O(\log n)}$ states for $J$ selector values; it then keeps the address while it scans the suffix. The width is polynomial and the function is unchanged, so the gap $1/N$ and the $\PS$-hardness carry over. Only the $O(\log N)$ selector bits are read before their time. Membership in $\PS$ is Lemma~\ref{lem:basic}(c).
\end{proof}

\section*{Reproducibility}

The small cases quoted in this paper (the type counts, the rank tables, the threshold collision at $N=6$, the counterexamples to the converse of Theorem~\ref{thm:cuts}(a), the tower pairs up to $N=24$, the quadratic packing numbers for $n\le7$, the value formula in the proof of Theorem~\ref{thm:sizecoupling} on four small circuits, Proposition~\ref{prop:onestep} on $600$ random pairs and Corollary~\ref{prop:complement} on $600$ random functions, and the examples of Sections~\ref{sec:defs} and~\ref{sec:uses}) were computed with an exact solver for the recursion of Lemma~\ref{lem:basic}(c), in rational arithmetic. The scripts, with a README that lists what each one checks, are available from the author.

\section*{Use of AI tools}

The author used Claude (Anthropic), a large language model, throughout this work: to develop and write out proofs from the author's notes, to draft and edit the text, to write and run the scripts that check the small cases, and to check the references. The author reviewed every statement and proof and takes full responsibility for the content.

\end{document}